\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,tikz-cd}
\usepackage[margin=30mm,top=28mm,bottom=29mm,headheight=14pt,headsep=10mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,fancyhdr,xcolor}
\definecolor{ink}{RGB}{27,66,91}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdfauthor={Chi Zhang},pdftitle={The weight-monodromy conjecture for Calabi-Yau threefolds}]{hyperref}
\usepackage{enumitem}
\setlist{itemsep=3pt,topsep=5pt,parsep=0pt,leftmargin=1.85em}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Ql}{\mathbb Q_\ell}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\cX}{\mathcal X}

\newcommand{\OO}{\mathcal O}
\newcommand{\A}{\mathrm A}
\newcommand{\T}{\mathrm T}
\newcommand{\HH}{\mathrm H}
\newcommand{\U}{\mathrm U}

\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\NS}{\operatorname{NS}}
\newcommand{\CH}{\operatorname{CH}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\supp}{\operatorname{Supp}}
\newcommand{\simq}{\sim_{\Q}}
\newcommand{\rat}{\dashrightarrow}
\newcommand{\id}{\mathrm{id}}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\dir}{\operatorname{div}}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\Bir}{\operatorname{Bir}}
\newcommand{\arxiv}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:#1}}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries The weight--monodromy conjecture\\[5pt]
for Calabi--Yau threefolds\par}
\vspace{10pt}
{\large Chi Zhang\par}
\vspace{5pt}
{\small 22 December 2026}
\end{center}

\begin{abstract}
Let $K$ be a finite extension of $\Q_p$ with $p>5$, and let $X/K$ be a smooth projective geometrically connected threefold with torsion canonical bundle. We prove Deligne's weight--monodromy conjecture for $X$ in every degree and for every prime $\ell\ne p$.
On a strictly semistable model we study the restriction map in degree two from the components of the special fibre to their pairwise intersections. We show that the intersection form on these surfaces is nondegenerate on the primitive part of the image.
Running the minimal model program first on the total space and then on the surviving components reduces the transcendental part of the pairing to a calculation with finite groups of isometries.
We use the semistable modification theorem of \cite{SR}. We invoke the announced Tate theorem for divisors over finite fields \cite{Tate} only when a pluricanonical form attains its minimum order on a single component.
\end{abstract}
\begingroup
\linespread{0.89}\small
\setlength{\parskip}{0pt}
\makeatletter
\let\origlsection\l@section
\renewcommand{\l@section}[2]{\vspace{-0.34em}\origlsection{#1}{#2}}
\makeatother
\tableofcontents
\endgroup
\clearpage

\begingroup
\linespread{1.015}\selectfont
\section{Introduction}\label{sec:intro}

\subsection{The weight--monodromy conjecture}
Let $X$ be a smooth projective variety over a local field $K$ with residue field $\F_q$ of characteristic $p$. Fix a prime $\ell\ne p$ and put
\[
                V^w=H^w_{\et}(X_{\overline K},\Ql).
\]
At a place of good reduction the eigenvalues of geometric Frobenius on $V^w$ have complex absolute value $q^{w/2}$, by smooth proper base change and the Weil conjectures \cite{DelI}. What becomes of this assertion at a place of bad reduction?

Consider an elliptic curve with split multiplicative reduction. Its first cohomology is an extension
\[
           0\longrightarrow\Ql\longrightarrow V^1
                    \longrightarrow\Ql(-1)\longrightarrow0 .
\]
The two weights are $0$ and $2$. The logarithm of inertia explains their symmetry about $1$ by identifying the quotient with the $(-1)$-twist of the subspace. Deligne's conjecture predicts precisely such a symmetry, in every degree and in every dimension.

By Grothendieck's local monodromy theorem \cite[Appendix]{ST}, inertia acts unipotently after a finite extension of $K$. Its logarithm gives a nilpotent operator $N:V^w\to V^w(-1)$. The monodromy filtration $M$, centred at zero, is the unique increasing filtration satisfying
\[
 NM_j\subset M_{j-2}(-1),\qquad
 N^j:\Gr^M_j V^w\xrightarrow{\ \sim\ }\Gr^M_{-j}V^w(-j)
                         \quad(j\ge0).
\]
In his address at the 1970 congress in Nice, Deligne formulated the relation between this filtration and weights \cite[\S\S8--9]{DelH}. In the above notation the \emph{weight--monodromy conjecture} asserts that
\begin{equation}\label{eq:wm}
          \Gr^M_j V^w\quad\text{is pure of weight }w+j
                   \qquad(w,j\in\Z).
\end{equation}
Thus the Frobenius eigenvalues are algebraic numbers of absolute value $q^{(w+j)/2}$ under every complex embedding. We record the finite-extension argument, since the proof will use both a semistable extension and an unramified splitting extension. After a finite extension inertia is unipotent. Restriction to any smaller open inertia subgroup replaces the normalized logarithm by a nonzero scalar multiple when the tame parameter is changed. This leaves the monodromy filtration unchanged, by its defining conditions. The filtration is stable under the Galois group because conjugation scales $N$ after forgetting the twist. On a graded piece, unipotent inertia acts trivially since $N$ lowers the filtration by two.

For a finite extension $K'/K$ of residue degree $f$, take a geometric Frobenius lift $F$ for $K$ and $F'$ for $K'$. On the graded pieces the inertia image is finite. Thus there exists $a>0$ with $(F')^a=F^{fa}$ on these pieces. Indeed, write $F'=uF^f$ with $u$ in the finite inertia image. Take a power for which $F^f$ acts trivially by conjugation on that finite group, and then a further power killing the remaining inertia element. For an eigenvalue $\alpha$ of $F$, purity at weight $b$ over $K'$ now gives
\[
             |\alpha|^{fa}=(q^f)^{ab/2}
             \quad\Longleftrightarrow\quad |\alpha|=q^{b/2}
\]
for every complex embedding, and algebraicity follows from that of $\alpha^{fa}$. This proves descent of \eqref{eq:wm}.

\medskip\noindent\textit{From curves to higher dimensions.}
Grothendieck's monodromy pairing gives the assertion for $H^1$ of abelian varieties \cite[Exp.~IX]{SGA}. This yields the case of curves by passage to the Jacobian and that of abelian varieties in all degrees by exterior powers. The parallel theory for degenerations over a complex disc was developed by Schmid and Steenbrink \cite{Schmid,Steen}. In equal characteristic, Deligne's theorem on local monodromy of pure sheaves on curves over finite fields \cite[Th\'eor\`eme 1.8.4]{DelII} gives the result for families over such curves. The passage to general local fields of positive characteristic is treated by Terasoma and T.~Ito \cite{Ter,ItE}. From now on $K/\Q_p$ is finite.

In mixed characteristic Rapoport and Zink \cite{RZ} constructed the weight spectral sequence of a strictly semistable model. Its first page is built from the cohomology of the intersections of components of the special fibre. The terms in the $b$-th row are pure of weight $b$, so the sequence degenerates at $E_2$. See also Nakayama \cite{Nak} for a more general degeneration theorem. Does $N$ induce isomorphisms
\[
              N^r:E_2^{-r,w+r}(r)\longrightarrow E_2^{r,w-r}
                  \qquad(r\ge0)?
\]
On the first page the corresponding isomorphisms are visible term by term. Passage to kernels and images of the first differential is the difficulty. Rapoport and Zink settled it for semistable surfaces. De Jong's alterations \cite[Theorem 6.5]{dJ} and the trace map \cite[Lemma 6.1]{ItU} give the general surface case. By weak and hard Lefschetz, $H^2$ of a higher-dimensional variety is a direct summand of $H^2$ of a smooth surface section. Duality then gives the full range $w\le2$ and $w\ge 2\dim X-2$ \cite[Lemma 3.9]{TS}, \cite[Theorem 3.2]{KI}. For a threefold the only degree left is $w=3$.

\medskip\noindent\textit{Pairings on the strata.}
Morihiko Saito \cite[Theorem 0.2 and \S2.7]{Sa} identified the remaining obstruction in dimension three with the nondegeneracy of a pairing on a space of classes on the double surfaces. He also treated certain degenerations of hypersurfaces \cite[\S2.8]{Sa}. T.~Ito \cite[Theorem 1.2]{Ito} proved the conjecture for threefolds admitting a projective strictly semistable model in which the geometric Picard number of every component of the special fibre equals its second Betti number. In that case restrictions from $H^2$ of the components are divisor classes, and the Hodge index theorem controls their primitive parts. Related arguments using algebraic cycles on all strata occur in Ito's work on $p$-adic uniformization \cite[Proposition 5.7]{ItU} and in the work of Raskind and Xarles on totally degenerate reduction \cite{RX}.

Consider the product of a K3 surface with good reduction and an elliptic curve with split multiplicative reduction of type $I_n$, $n\ge3$. If the geometric K3 special fibre $S$ has transcendental classes, the components $S\times\PP^1$ of the product model fail Ito's hypothesis. Yet each such class on a component restricts to the \emph{same} class on its two double surfaces. This relation is enough to control the pairing, as we will see in Example~\ref{ex:cycle}.

\medskip\noindent\textit{Uniformization and automorphy.}
For varieties uniformized by Drinfeld upper half spaces, T.~Ito \cite{ItU} proved the conjecture by studying the strata of the natural model. Dat's work treats the Drinfeld tower and its coverings \cite{Dat,DatT}, and Mieda \cite{Mie} considered products of upper half spaces. The work of Harris--Taylor, Taylor--Yoshida, Boyer, Shin and Caraiani on nearby cycles and local--global compatibility gives purity results for particular Shimura varieties and the representations occurring in their cohomology \cite{HT,TY,Boy,BoyP,Shin,Car}.

Using potential automorphy, Patrikis and Taylor \cite[Corollaries B and 2.3]{PT} prove purity at finite places for the cohomology in a given degree of a smooth projective variety over a totally real number field when all Hodge numbers in that degree are at most one at every embedding. For a Calabi--Yau threefold with $h^{2,1}\le1$ over such a field this applies to $H^3$. Neither such a global field of definition nor this bound on $h^{2,1}$ is part of our hypotheses.

\medskip\noindent\textit{Tilting and complete intersections.}
Scholze \cite[Theorem 9.6]{Sch} used perfectoid spaces to transfer the equal characteristic theorem to smooth set-theoretic complete intersections in smooth projective toric varieties. In particular this includes every smooth quintic threefold in $\PP^4$. Wear \cite[Theorem 1.1.2]{Wear} obtained an analogue for complete intersections in abelian varieties. Goel \cite[Theorem A]{Goel} has recently announced an extension to complete intersections cut out by powers of a common ample line bundle on classical flag varieties.

The general approximation problem suggested by this method is formulated in \cite[Conjecture 2.15]{Survey}. A proposed topological obstruction to that approximation appears in \cite{Zha}. Can one use the intrinsic geometry of a threefold over $K$ to control the restriction maps of its special fibre?

\medskip\noindent\textit{Other cohomology theories.}
The $p$-adic analogue of \eqref{eq:wm}, formulated by Jannsen \cite[p.~347]{Jan}, concerns the monodromy operator on Hyodo--Kato cohomology. Mokrane \cite{Mok} constructed the weight spectral sequence in this setting and proved the conjecture in dimension at most two. See also Nakkajima \cite{Nakk05}. De Shalit and T.~Ito treated $p$-adically uniformized varieties \cite{Shalit,ItU}. In equal characteristic the corresponding results in rigid cohomology are due to Crew and to Lazda--P\'al \cite{Crew,LP}. Binda, H.~Kato and Vezzani \cite{BKV} used rigid analytic motives to carry Scholze's argument over to $p$-adic cohomology for smooth scheme-theoretic complete intersections in smooth projective toric varieties.

\medskip\noindent\textit{Recent work on purity.}
Betts and Litt \cite{BL} established weight--monodromy for the pro-unipotent fundamental group in both \'etale and crystalline cohomology. K.~Ito \cite{KI} proved a torsion analogue in several cases. Hansen and Zavyalov \cite[Theorem 1.4.3]{HZ} studied local purity for nearby cycles of rigid spaces under a local coordinate hypothesis. Esnault and Kerz \cite{EK} used semistable Lefschetz pencils to isolate the passage from purity of perverse sheaves to purity of their cohomology. In a different direction, K.~Ito and Zou \cite[Theorem B]{IZ} obtained weight--monodromy for hyper-K\"ahler varieties by relating their cohomology to degree two. Those varieties have even dimension. Nakkajima \cite[Theorem 1.1]{Nakk} gives a criterion using a compatible logarithmic lifting of the special fibre and its strata. The existence of a semistable model alone supplies no such lifting.

\medskip\noindent\textit{Degenerations of Calabi--Yau varieties.}
Matsumoto \cite[\S\S2--3]{Mat} used a mixed-characteristic minimal model program and a weight spectral sequence to study potential good reduction of K3 surfaces. In that setting the surface case of weight--monodromy was already available. For threefolds our aim is to use the operations of the program to establish a pairing criterion for weight--monodromy itself.

In characteristic zero Nicaise and Xu \cite{NX} identified the essential skeleton with the skeleton of a good minimal dlt model. Koll\'ar and Xu \cite{KX} studied the dual complexes of log Calabi--Yau pairs. These results suggest looking first at the components on which a pluricanonical form has minimum order.

For threefolds in residue characteristic $p>5$, Chiarellotto and Lazda \cite[\S11]{CL} studied maximal monodromy on $H^3$ for minimal degenerations of geometrically simply connected Calabi--Yau threefolds. Their Proposition 11.7 shows that a disconnected reduced strict normal crossings anticanonical divisor on a smooth projective threefold has exactly two irreducible components. In their proof these components have degree one on the generic Mori fibre. Their Proposition 11.11 deduces $N^3\ne0$ from a Type IV degeneration assuming weight--monodromy. We return to this implication in Section~\ref{sec:inputs}. Here the boundary can be connected and the initial model need not be minimal. Our aim is to recover the pairing on the original double surfaces from the geometry of both the discarded components and the components that remain.

\subsection{Main theorem}

\begin{theorem}\label{thm:main}
Let $K$ be a finite extension of $\Q_p$ with $p>5$. Let $X$ be a smooth projective geometrically connected threefold over $K$ with $K_X\simq0$. Then for every prime $\ell\ne p$ and all integers $w,j$,
\[
       \Gr^M_j H^w_{\et}(X_{\overline K},\Ql)
                      \quad\text{is pure of weight } w+j .
\]
\end{theorem}

In particular the theorem applies to Calabi--Yau threefolds with $\omega_X\simeq\OO_X$ and $H^1(X,\OO_X)=H^2(X,\OO_X)=0$. We use only the torsion of the canonical bundle. We impose no condition on a projective embedding, the Hodge numbers or the reduction type.

The proof in Section~\ref{sec:graph} uses the semistable modification theorem \cite[Theorem A]{SR} and the finite-field case of OpenAI's announced theorem on Tate classes of divisors \cite{Tate}. We state the geometric argument separately as Theorem~\ref{thm:model}. It uses neither input and singles out the component on which we may need Tate. The bound $p>5$ comes from the birational geometry in Sections~\ref{sec:fibred}--\ref{sec:min}.

\medskip
\subsection{How the contractions determine the restriction image}
Choose a projective strictly semistable model $\cX$ after a finite extension of $K$. It is important here that the modification in \cite{SR} leaves the generic fibre unchanged. An alteration with smooth projective source gives a direct summand in cohomology by trace, but its source can acquire a ramification divisor and lose the condition $K_X\simq0$.

Let $A_v$ be the components of the geometric special fibre and $S_e$ the connected components of their pairwise intersections. Put $\HH(P)=H^2_{\et}(P,\Ql(1))$. By Saito's criterion it suffices to prove nondegeneracy of the intersection form on the primitive part of the image of
\[
 \rho:\bigoplus_v\HH(A_v)\longrightarrow\bigoplus_e\HH(S_e),
       \qquad (x_v)_v\longmapsto
                 \bigl(x_w|_{S_e}-x_v|_{S_e}\bigr)_{e:v\to w}.
\]
Here primitivity means orthogonality on each $S_e$ to the restriction of a fixed relative polarization. The divisor classes are accessible by the Hodge index theorem. The problem is to describe the rest of the image in the orthogonal sum of the spaces
\[
            \T(S_e)=\bigl(\NS(S_e)\otimes\Ql\bigr)^\perp
                         \ \subset\ \HH(S_e).
\]
Each $\T(S_e)$ is nondegenerate, but a subspace of their sum can be degenerate.

Choose a trivialization of a power of $\omega_X$. Its orders along the $A_v$, divided by that power and translated to have minimum zero, give
\[
 K_{\cX/\OO_K}+Y\simq\sum_v a_v A_v,\qquad
         Y=\sum_v A_v,\quad a_v\ge0,\quad\min_v a_v=0 .
\]
In Section~\ref{sec:mmp} we run the relative minimal model program (MMP) for this divisor on the fourfold $\cX$ \cite{HW}. It removes precisely the components with $a_v>0$. We continue to compute $\rho$ on the original smooth strata throughout. The contractions tell us in which order to project away the coordinates of $\im\rho$.

Here is the key calculation. Suppose a divisorial contraction removes a component $E$ with two-dimensional image. On its normalization $V$ let $D$ be the boundary cut out by the other components. Let $C$ be the generic fibre over the base of the Stein factorization of the map to the centre. Adjunction and negativity give
\[
       2p_a(C)-2+\deg(D|_C)<0 .
\]
Another component meets the contracted ray positively, so $\deg(D|_C)>0$. Hence $p_a(C)=0$ and $\deg(D|_C)=1$. There is just one horizontal surface, birational to the Stein base. A double surface contracted to a point or a curve is birationally ruled and has zero transcendental part.

Why does the degree-one assertion allow us to remove a coordinate? For the fibrations arising here, Proposition~\ref{prop:diag} shows by a decomposition of the diagonal that degree-two cohomology modulo divisors comes from the base. Moreover, the induced classes restrict on each original double surface by the rational map of that surface to the base. If the horizontal surface is still among the original surfaces being followed, the column of $E$ supplies \emph{the entire summand} $\T(S_e)$ and vanishes at all other surviving coordinates. If $U_i$ is the projected transcendental image just before this step and $U_{i+1}$ the image afterwards, we obtain
\[
                        U_i=\T(S_e)\perp U_{i+1}.
\]
This identity explains the order of the projections. The same column may have nonzero entries on surfaces that disappeared at earlier steps.

If precisely one component remains, there are no double surfaces left. We use divisorial Tate only to ensure that the orthogonal complement of divisors on that original component restricts orthogonally to divisors on its incident surfaces. This is a question about algebraicity of the inverse Lefschetz image of a curve class.

Suppose now that at least two components remain. On the normalization $V$ of each of them adjunction gives $K_V+D\simq0$ with $D$ reduced and nonzero. In Section~\ref{sec:min} we run a second MMP, for $K_V$ on a threefold. It ends in a Mori fibre space $V'\to Z$. A base of dimension at most one contributes no transcendental classes. Over a surface the generic fibre $C$ is a conic, and the calculation above becomes
\[
                   -2+\deg(D'|_C)=0 .
\]
The only partitions of this horizontal degree are $1+1$ and $2$. Two rational sections identify two transcendental spaces by a birational isometry. A single bisection gives the fixed space of a birational involution.

To finish, take the orthogonal complement of the remaining image. A column of the form $(x,\epsilon f x)$, with $f$ an isometry and $\epsilon=\pm1$, imposes the equation $y_{e'}=-\epsilon f y_e$. A bisection imposes $y_e=-\iota^\star y_e$. A full coordinate forces the corresponding $y_e$ to vanish. In each connected component of the graph of these relations a spanning tree expresses all coordinates in terms of one vector $y$ on a single surface $S$. The remaining equations require $y$ to be invariant under a group $G$ of signed birational isometries. The theorem of Esnault and Srinivas \cite{ES} implies that $G$ is finite on $\T(S)$. Consequently
\[
              \frac{1}{|G|}\sum_{\sigma\in G}\sigma
\]
is a self-adjoint projector. Its image is nondegenerate, and the form on the corresponding tuples is the form on that image multiplied by the number of vertices. This proves nondegeneracy of the orthogonal complement and hence of the remaining transcendental image. Combining the orthogonal summands then gives the primitive pairing required by Saito.

\medskip\noindent\textit{Guide to the proof.}
The fixed-model statement is Theorem~\ref{thm:model}. Its two main ingredients are Proposition~\ref{prop:diag}, which gives restriction formulas on the original components, and Proposition~\ref{prop:elim}, which shows that the order of the fourfold contractions splits off entire surface summands. Between them, Lemma~\ref{lem:exception} and Proposition~\ref{prop:mori} explain why the relevant horizontal degrees are respectively one and two. Example~\ref{ex:two} gives a model on which the order of projection can be checked directly.

\endgroup
\section{The restriction pairing}\label{sec:pair}
\subsection{The theorem on a fixed model}
Let $K$ and $X$ be as in Theorem~\ref{thm:main}. Until the proof of that theorem we work with the following hypothesis.
\begin{description}[leftmargin=3.1em,style=multiline,labelwidth=2.6em]
\item[(SS)] After a finite extension of $K$ there is a regular, flat, projective model $\cX$ with reduced strict normal crossings special fibre and smooth strata.
\end{description}
Replace $K$ by this extension. Write $k=\overline{\F}_p$, and let $Y=\sum_{v\in I} A_v$ be the geometric special fibre. Each $A_v$ is smooth and projective. A double surface $S_e$ is a connected component of $A_v\cap A_w$ for distinct $v,w$. We index these surfaces individually, including parallel edges. All strata can be split over a finite unramified extension.

Choose a positive integer $n$ and a nowhere vanishing section $\sigma$ of $\omega_X^{\otimes n}$. View $\sigma$ as a rational section of $\omega_{\cX/\OO_K}^{\otimes n}$. All horizontal orders vanish since the section trivializes this line bundle on the generic fibre. Write
\[
   \dir_{\cX}(\sigma)=\sum_{v\in I} b_v A_v,\qquad
   b_{\min}=\min_v b_v,\qquad a_v=\frac{b_v-b_{\min}}{n}.
\]
The model is regular and the fibre is reduced, so the horizontal and vertical prime divisors used here are Cartier locally, and $\dir_{\cX}(\pi)=Y$ for a uniformizer $\pi$. In particular
$n(K_{\cX/\OO_K}+Y)\sim\sum_v b_v A_v+nY$.
Subtracting $(b_{\min}+n)Y$ does not change the linear equivalence class. Dividing by $n$ gives
\begin{equation}\label{eq:height}
 K_{\cX/\OO_K}+Y\simq \sum_{v}a_v A_v,\qquad
 a_v\ge0,\qquad I_0=\{v:a_v=0\}\ne\varnothing .
\end{equation}
Here and below vertical expressions are taken after splitting the components. Choices of section change the unnormalized orders by a common constant because the generic fibre is geometrically connected and proper. Passing to a common multiple shows that $I_0$ is independent of $n$.

For a smooth projective variety $P/k$ put
$\HH(P)=H^2_{\et}(P,\Ql(1))$ and $\A(P)=\NS(P)\otimes_{\Z}\Ql\subset\HH(P)$.
Fix the class $h$ of a relatively ample line bundle on $\cX$. If $I_0=\{v_0\}$, write $A_0=A_{v_0}$ and impose the inclusion below on each double surface of this \emph{original} smooth component.
\begin{equation}\tag{C}\label{eq:C}
 (i_e)_*\A(S_e)\ \subset\ h_{A_0}\cup\A(A_0)
 \ \subset\ H^4_{\et}(A_0,\Ql(2))
 \qquad(i_e:S_e\hookrightarrow A_0).
\end{equation}
Only incident surfaces occur in \eqref{eq:C}. In particular the condition is empty for a smooth model.

\par\penalty-400
\begin{theorem}\label{thm:model}
For $X/K$ as above, assume \textup{(SS)}. For a fixed $\ell\ne p$, \eqref{eq:wm} holds in every degree in each of the following cases.
\nopagebreak
\begin{enumerate}[label=\textup{(\roman*)}]
\item $|I_0|\ge2$.\nopagebreak
\item $I_0=\{v_0\}$ and \eqref{eq:C} holds for $A_0$.
\end{enumerate}
\end{theorem}

A reducible special fibre can have just one component of minimum order, as the blowup in Section~\ref{sec:inputs} illustrates. The distinction between \textup{(i)} and \textup{(ii)} is a distinction about the divisor in \eqref{eq:height}.

\subsection{From the weight spectral sequence to double surfaces}
Write $Y^{(r)}$ for the disjoint union of the $r$-fold intersections, each taken once. Thus $Y^{(1)}$ is the disjoint union of the $A_v$ and $Y^{(2)}$ is the disjoint union of the $S_e$. Choose a total ordering of the components, orient each edge from the smaller index to the larger one, and set
\begin{equation}\label{eq:rho}
 \rho:\bigoplus_v\HH(A_v)\longrightarrow B=\bigoplus_e\HH(S_e),
 \qquad (\rho x)_e=x_w|_{S_e}-x_v|_{S_e}\quad(e:v\to w).
\end{equation}
Changing an orientation negates one coordinate, an isometry for the form
\[
 (x,y)_B=\sum_e (x_e,y_e)_{S_e},\qquad
 (a,b)_S=\tr_S(a\cup b)\in\Ql.
\]
Here $\tr_S:H^4_{\et}(S,\Ql(2))\xrightarrow{\sim}\Ql$ is the trace. On a surface, the primitive subspace in degree two is the kernel of cup product with the polarization. Hence the primitive subspace of $B$ is
\[
 P=\ker\left(B\longrightarrow\bigoplus_e\Ql,\quad
         (x_e)\longmapsto ((x_e,h_{S_e})_{S_e})_e\right).
\]
In particular there is one equation for \emph{each} connected double surface. Orthogonality to the single vector $(h_{S_e})_e$ would impose only the sum of these equations.

\begin{proposition}[Saito's criterion in dimension three]\label{prop:saito}
It suffices for \eqref{eq:wm} that the pairing on $P\cap\im\rho$ be nondegenerate.
\end{proposition}
\begin{proof}
We explain the use of \cite[Theorem 0.2 and \S2.7]{Sa}, including the indices of the restriction map. For the arithmetic model over the finite residue field, the Rapoport--Zink spectral sequence \cite{RZ,Ito} has terms
\begin{equation}\label{eq:rz}
 E_1^{-r,w+r}=
 \bigoplus_{b\ge\max(0,-r)}
 H^{w-r-2b}_{\et}(Y^{(2b+r+1)},\Ql)(-r-b)
 \ \Longrightarrow\ V^w .
\end{equation}
Cohomology is taken over $k$. The differential $d_1$ is the sum of alternating restrictions and Gysin maps. On the first page $N$ shifts bidegrees by $(2,-2)$ and introduces the Tate twist $(-1)$ on the target. On the common summands it acts by the identity with the indicated twist.

Each summand in \eqref{eq:rz} has weight
$(w-r-2b)+2(r+b)=w+r$ by \cite{DelII}. Thus each row is pure of its row index. For $a\ge2$, the differential $d_a$ changes that index by $1-a$. Its source and target have disjoint Frobenius spectra, so it vanishes. Write $W$ for the resulting weight filtration on the abutment, with
$\Gr^W_{w+r} V^w=E_2^{-r,w+r}$. We have $N W_i\subset W_{i-2}(-1)$. If
\[
 N^r:E_2^{-r,w+r}(r)\xrightarrow{\sim} E_2^{r,w-r}\qquad (r\ge0),
\]
then $(W_{w+j})_j$ satisfies the defining conditions of the monodromy filtration centred at zero. Uniqueness gives $M_j=W_{w+j}$, proving the required purity.

For clarity, the two entries at either end of the map with $w=3$, $r=1$, before taking $d_1$-cohomology, are
\[
\begin{aligned}
 E_1^{-1,4}(1)&=H^2(Y^{(2)})\oplus H^0(Y^{(4)})(-1),\\
 E_1^{1,2}&=H^2(Y^{(2)})\oplus H^0(Y^{(4)})(-1).
\end{aligned}
\]
Here $H^j$ denotes untwisted \'etale cohomology with coefficients in $\Ql$. For the second entry the incoming differential has source
$E_1^{0,2}=H^2(Y^{(1)})\oplus H^0(Y^{(3)})(-1)$.
The block from $H^2(Y^{(1)})$ to $H^2(Y^{(2)})$, after twisting both by $(1)$, is exactly \eqref{eq:rho}. The second source summand also has a Gysin block into the double surfaces. It would therefore be incorrect to identify $E_2^{1,2}(1)$ simply with the cokernel of $\rho$.

To display all the relevant blocks of $d_1$, abbreviate the groups using $A,C,D$ for the single, triple and quadruple strata. The superscripts record cohomological degree.
\[
\begin{aligned}
 A^2&=H^2(Y^{(1)})(1), & A^4&=H^4(Y^{(1)})(2),\\
 C^0&=H^0(Y^{(3)}), & C^2&=H^2(Y^{(3)})(1),\\
 D^0&=H^0(Y^{(4)}), & B&=H^2(Y^{(2)})(1).
\end{aligned}
\]
Twist the row of weight four by $(2)$ and the row of weight two by $(1)$. The three terms centred at each of the two entries above then form the diagram of \cite[\S4]{Ito}
\[
\begin{tikzcd}[column sep=large,row sep=large]
 C^0 \arrow[r,"d_-"] \arrow[d,hook,"j"'] &
 B\oplus D^0 \arrow[r,"d_+"] \arrow[d,equal] &
 A^4\oplus C^2 \arrow[d,two heads,"p"]\\
 A^2\oplus C^0 \arrow[r,"\partial_-"'] &
 B\oplus D^0 \arrow[r,"\partial_+"'] &
 C^2 .
\end{tikzcd}
\]
Here $j(c)=(0,c)$ and $p(a,c)=c$. Using $\rho$ and $\gamma$ for the alternating restriction and Gysin maps in the degrees indicated by each argument, the four differentials are
\[
\begin{aligned}
 d_-(c)&=(\gamma c,\rho c),&
 d_+(b,z)&=(\gamma b,\rho b+\gamma z),\\
 \partial_-(a,c)&=(\rho a+\gamma c,\rho c),&
 \partial_+(b,z)&=\rho b+\gamma z .
\end{aligned}
\]
In particular $\partial_-j=d_-$ and $p d_+=\partial_+$. The central vertical map induces
\[
     \frac{\ker d_+}{\im d_-}\longrightarrow
     \frac{\ker\partial_+}{\im\partial_-},
                 \qquad [(b,z)]\longmapsto[(b,z)].
\]
Its kernel is $(\ker d_+\cap\im\partial_-)/\im d_-$. Thus the identity on the middle terms leaves a genuine problem about the two images. This explains the need for a pairing criterion before the geometry of the double surfaces can settle the question.

We use the reduction of the full differential to primitive pairings in \cite[\S2.7, (2.7.1)]{Sa}. For a projective strictly semistable threefold degeneration over a henselian discrete valuation ring with finite residue field, the two tests there concern
\[
 H^3(Y^{(1)})_{\rm prim}\cap\im\gamma,\qquad
 H^2(Y^{(2)})_{\rm prim}\cap\im\rho ,
\]
where the twists on the maps are suppressed and $\gamma$ is the alternating Gysin map from degree one on $Y^{(2)}$. The first pairing is nondegenerate by Saito's hyperplane-section argument in the same paragraph, using the surface case of weight--monodromy. The model in \textup{(SS)} is projective, and a high multiple of the chosen polarization gives a projective embedding. One may enlarge the finite residue field to choose a general section meeting all strata transversally. Multiplying $h$ by a nonzero integer leaves every primitive kernel unchanged. The second pairing, after twisting by $(1)$, is the restriction of $(\ ,\ )_B$ to $P\cap\im\rho$. This proves the proposition.
\end{proof}

\subsection{Separating the algebraic and transcendental images}
For a smooth projective surface $S$ define $\T(S)=\A(S)^\perp$. We use the word \emph{transcendental} for this orthogonal complement, without imposing a condition on Frobenius eigenvalues. For a smooth projective threefold $A$ put
\[
 (x,y)_{h_A}=\tr_A(x\cup y\cup h_A),\qquad
 \U(A)=\A(A)^{\perp_{h_A}}\ \subset\ \HH(A).
\]
The divisor class map on $\NS\otimes\Ql$ is injective by the Kummer sequence. On $\HH(S)$ the form is perfect by Poincar\'e duality. On $\HH(A)$ it is perfect because the map
\[
 L_A:\HH(A)\longrightarrow H^4_{\et}(A,\Ql(2)),\qquad x\longmapsto h_A\cup x
\]
is an isomorphism by hard Lefschetz. On divisor classes in either dimension the restriction of the form is nondegenerate by the index theorem for divisors. Indeed on the rational N\'eron--Severi space it has a positive line spanned by $h$ and is negative definite on its orthogonal complement after extending to $\mathbb R$. Its rational Gram determinant remains nonzero over $\Ql$. Consequently
\begin{equation}\label{eq:orthA}
 \HH(S)=\A(S)\perp\T(S),\qquad
 \HH(A)=\A(A)\perp\U(A).
\end{equation}
By definition a vector in $\U(A)$ annihilates all classes in $L_A\A(A)$. To deduce that it annihilates the class of a particular curve on $A$ one needs a further argument.

Set $B_{\rm alg}=\bigoplus_e\A(S_e)$ and $B_{\rm tr}=\bigoplus_e\T(S_e)$. Write $i_{ve}:S_e\hookrightarrow A_v$ for an incidence. The compatibility we need is
\begin{equation}\label{eq:restrictU}
 i_{ve}^*\U(A_v)\subset\T(S_e)\qquad\text{for every incidence }(v,e).
\end{equation}
For a removed component and for each of several surviving components we will deduce this from a fibration. For a unique surviving component it follows from \eqref{eq:C}.

\begin{lemma}\label{lem:split}
Under \eqref{eq:restrictU}, it suffices to prove nondegeneracy of the subspace
\[
                 U=\rho\left(\bigoplus_v\U(A_v)\right)\subset B_{\rm tr}.
\]
\end{lemma}
\begin{proof}
Put $D=\rho(\bigoplus_v\A(A_v))$. Pullback preserves divisor classes, so $D\subset B_{\rm alg}$. By \eqref{eq:orthA} and \eqref{eq:restrictU}, every element of $\im\rho$ is the sum of an element of $D$ and an element of $U$, uniquely because $B_{\rm alg}\cap B_{\rm tr}=0$. Each $\T(S_e)$ is contained in $h_{S_e}^{\perp}$, whence $U\subset P$. For $d\in D$ and $u\in U$ this gives $d+u\in P$ if and only if $d\in P$. Thus
\begin{equation}\label{eq:primitiveSum}
       P\cap\im\rho=(P\cap D)\perp U.
\end{equation}

For the first summand, form the rational restriction map $\rho_{\Q}$ on the direct sums of N\'eron--Severi spaces tensored with $\Q$. On its target define $\lambda_{\Q}$ by the intersection numbers with the several $h_{S_e}$. Scalar extension is exact, so
\[
       P\cap D=
       \ker\bigl(\lambda_{\Q}|_{\im\rho_{\Q}}\bigr)
                       \otimes_{\Q}\Ql .
\]
For a nonzero real tuple in this kernel, each nonzero coordinate has strictly negative square by the surface Hodge index theorem, and the squares add. A rational basis therefore gives a Gram matrix of nonzero determinant, which stays invertible over $\Ql$. The rational description of this subspace is important. Negative definiteness over $\mathbb R$ gives no such conclusion for an arbitrary $\Ql$-subspace after extension of scalars. The assertion now follows from \eqref{eq:primitiveSum} and Proposition~\ref{prop:saito}.
\end{proof}

\begin{lemma}\label{lem:one}
For the original component $A_0$, condition \eqref{eq:C} is equivalent to \eqref{eq:restrictU} at all its incidences. Divisorial Tate for $A_0$ over the finite extensions of a field of definition implies \eqref{eq:C}.
\end{lemma}
\begin{proof}
Take $i=i_e:S_e\hookrightarrow A_0$ and $d\in\A(S_e)$. By hard Lefschetz there is a unique $z_d=L_{A_0}^{-1}i_*d$. The projection formula gives, for every $x\in\U(A_0)$,
\begin{equation}\label{eq:adjC}
 (i^*x,d)_{S_e}=\tr_{A_0}(x\cup i_*d)
              =\tr_{A_0}(x\cup h_{A_0}\cup z_d)=(x,z_d)_{h_{A_0}}.
\end{equation}
The left hand side vanishes for every $d$ precisely when $i^*x\in\T(S_e)$. For fixed $d$ the right hand side vanishes for every $x\in\U(A_0)$ precisely when $z_d\in\A(A_0)$, by double orthogonality in \eqref{eq:orthA}. This proves both implications.

To establish the inclusion by Tate, first take $d$ to be the class of an integral divisor. The component, the immersion, the divisor and the polarization descend together to some finite field $k_0\subset k$, since they involve only finitely many coefficients. For $\sigma\in\operatorname{Gal}(k/k_0)$,
\[
 L_{A_0}(\sigma z_d)=\sigma L_{A_0}(z_d)=\sigma i_*d=i_*d.
\]
Thus $z_d$ is fixed. Surjectivity of the rational divisor class map onto these invariants puts $z_d$ in $\A(A_0)$. The classes of integral divisors span $\A(S_e)$, which gives the assertion by linearity. Only fixed vectors enter this argument, so Frobenius semisimplicity is unnecessary.
\end{proof}

\section{Restriction from a fibred threefold}\label{sec:fibred}

We work over $k=\overline{\F}_p$, with $p>5$. The geometric difficulty is that a fibration may exist only on a birational model of $A_v$, whereas the map \eqref{eq:rho} uses the actual inclusions $S_e\hookrightarrow A_v$. We will prove two assertions about the induced rational map. Its graph pulls back enough classes to account for the whole complement of the divisors in degree two. Moreover, these classes restrict to an original surface by the graph of the restricted rational map, even along a divisor which disappears on the birational model. The second assertion will give the individual entries of the column of $A_v$ in \eqref{eq:rho}.

\subsection{Correspondences and classes supported on the boundary}

For smooth projective integral varieties $P,Q$, we let cycles on $P\times Q$ act from the \emph{second} factor to the first. If $q=\dim Q$ and $C\in\CH^q(P\times Q)_{\Q}$, set
\[
 C^\star x=(\pr_1)_*\bigl(\operatorname{cl}(C)\cup\pr_2^*x\bigr),
 \qquad x\in\HH(Q).
\]
Here $\operatorname{cl}(C)$ has degree $2q$ and twist $q$, and integration along $\pr_1$ removes precisely these shifts. Thus $C^\star x\in\HH(P)$. For $g:P\rat Q$ write $G_g$ for its graph closure and $g^\star=[G_g]^\star$. Over the domain of $g$, this expression is the ordinary pullback, by the projection formula for the graph embedding. We use the compatibility of cycle classes with proper pushforward, products and pullback between smooth varieties. For the corresponding operations on cycles see \cite[Chs.~1, 6, 8 and 16]{Fu}.

The transposed graph acts in complementary degree. More precisely, writing $n=\dim P$, we have
\begin{align*}
 g_\star y
  &=(\pr_2)_*\bigl(\operatorname{cl}(G_g)\cup\pr_1^*y\bigr)
    \in H^{2q-2}_{\et}(Q,\Ql(q-1)),\\
 \tr_P(g^\star x\cup y)&=\tr_Q(x\cup g_\star y)
 \qquad\bigl(y\in H^{2n-2}_{\et}(P,\Ql(n-1))\bigr).
\end{align*}
This follows by computing both traces on $P\times Q$. In particular, if $q=2$, the transpose sends the class of a curve on $P$ to a divisor class on $Q$. Indeed the intersection with $G_g$ has dimension one as a Chow class and proper pushforward gives a one-cycle on $Q$. The formula includes curves in the indeterminacy locus, since it uses the intersection product on the smooth ambient product.

\medskip\noindent\emph{Support in degree two.}
Let $O\subset P$ be a dense open. We will use the inclusion
\begin{equation}\label{eq:fibsupport}
 \ker\bigl(\HH(P)\longrightarrow H^2_{\et}(O,\Ql(1))\bigr)
 \ \subset\ \A(P).
\end{equation}
Remove from $P$ the boundary components of codimension at least two, the singular loci of the boundary divisors, and their pairwise intersections. Write $P^\circ$ for the result. Restriction to $P^\circ$ is injective in degree two. In fact the removed set has a finite stratification by smooth locally closed subsets of codimension at least two. Remove these successively, each closed in the open then under consideration. Purity for a smooth pair makes the degree-two group with supports vanish at each step, since its degree after the purity shift is at most $2-4$. On $P^\circ$ the boundary is a disjoint union of smooth irreducible divisors $D_j^\circ$. Localization and purity now give the exact sequence
\[
 \bigoplus_j H^0_{\et}(D_j^\circ,\Ql)
 \longrightarrow H^2_{\et}(P^\circ,\Ql(1))
 \longrightarrow H^2_{\et}(O,\Ql(1)).
\]
The generator on $D_j^\circ$ maps to the restriction of the divisor class of its closure in $P$. This proves \eqref{eq:fibsupport}. For these purity and Gysin maps see \cite[\S16]{MilEt}, applied with finite coefficients and then with $\Ql$-coefficients.

If $P,Q$ are surfaces, every correspondence of codimension two sends divisor classes to divisor classes. Applying this also to its transpose shows that it carries $\T(Q)$ into $\T(P)$. Two such operations on $\T(Q)$ that agree on a dense open of $P$ therefore agree everywhere. Their difference lies in $\A(P)$ by \eqref{eq:fibsupport} and in $\T(P)$ by transposition, and $\A(P)\cap\T(P)=0$ by the index theorem. We use this argument each time we pass from an open calculation to an equality on a complete surface.

\subsection{Maps between surfaces}

\begin{lemma}\label{lem:surf}
Let $g:S\rat Z$ be a rational map of smooth projective integral surfaces.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If the image has dimension at most one, $g^\star\T(Z)=0$.
\item If $g$ is dominant of degree $d$, then
$(g^\star u,g^\star v)_S=d(u,v)_Z$ for $u,v\in\T(Z)$. Birational maps act functorially by isometries on $\T$.
\item If $d=2$ and the extension is separable, with birational involution $\iota$ of $S$, then $g^\star\T(Z)=\T(S)^{\iota^\star}$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{(a)} A constant map factors through a point, whose degree-two cohomology is zero. In the curve case let $j:C\to Z$ be the normalization of the image curve followed by its inclusion. The map $g$ factors through $C$ on a dense open. For $t\in\T(Z)$ we have
\[
 \tr_C(j^*t)=\tr_Z(t\cup j_*1)=0,
\]
because $j_*1$ is the class of the image divisor. The trace is an isomorphism $H^2_{\et}(C,\Ql(1))\to\Ql$. Hence $g^\star t$ vanishes on a dense open and belongs to $\T(S)$, which proves the claim by \eqref{eq:fibsupport}.

\emph{(b)} Resolve the graph to obtain a smooth projective surface $S'$ and morphisms
\[
 S\xleftarrow{\ b\ } S'\xrightarrow{\ a\ }Z,
 \qquad b\ \text{birational},\qquad [k(S'):k(Z)]=d.
\]
The graph class is $(b,a)_*[S']$, so $g^\star=b_*a^*$ and $g_\star=a_*b^*$. On $\T(S')$ one has $b^*b_*=\id$. Indeed the equality holds over the isomorphism locus, and both terms preserve the transcendental space. Also $b_*b^*=\id$ by the projection formula and $\deg b=1$. Thus $b^*$ identifies $\T(S)$ isometrically with $\T(S')$, and $b^*g^\star u=a^*u$ there. It follows that
\[
 (g^\star u,g^\star v)_S
 =\tr_{S'}(a^*u\cup a^*v)
 =\tr_Z(u\cup v\cup a_*1)
 =d(u,v)_Z.
\]
This calculation uses the full field degree. For composable birational maps compare the graph action of the composite with the composite of the two pullbacks in reverse order. They agree where both maps are isomorphisms, so their actions on $\T$ agree by \eqref{eq:fibsupport}. Applying this to a birational inverse proves that the degree-one isometries are onto.

\emph{(c)} The nonidentity automorphism of the quadratic extension induces a birational involution $\iota'$ on $S'$ corresponding to $\iota$ under $b$. Shrink $Z$ to a dense open $Z^\circ$ over which $a$ is finite \'etale. This is possible by properness, generic finiteness and separability. The normal scheme $a^{-1}Z^\circ$ is the normalization of $Z^\circ$ in $k(S')$, so the involution acts regularly there. The fibre product of this double cover with itself is the disjoint union of the graphs of the identity and of $\iota'$. Pulling back the trace of the cover thus gives $a^*a_*v=v+(\iota')^\star v$ on $a^{-1}Z^\circ$ for $v\in\T(S')$. Each side lies in $\T(S')$, so the equality holds on $S'$. Transporting by $b^*$ yields
\[
                 g^\star g_\star v=v+\iota^\star v
                 \qquad(v\in\T(S)).
\]
Likewise $\iota^\star g^\star t=g^\star t$ by restriction to the cover. If $v$ is fixed, the displayed formula expresses it as $g^\star(\tfrac12 g_\star v)$ with $g_\star v\in\T(Z)$. This remains valid for $\ell=2$ since the coefficients are rational.
\end{proof}

\subsection{A relative decomposition of the diagonal}

Let $A$ be a smooth projective integral threefold birational to a normal projective threefold $V$. Suppose $f:V\to Z$ is a projective contraction with normal base, $f_*\OO_V=\OO_Z$, and $d=\dim Z\le2$. Assume there is an effective rational boundary $\Delta$ such that $(V,\Delta)$ is Kawamata log terminal \textup{(klt)} and $-(K_V+\Delta)$ is $f$-ample. Let $r:Z'\to Z$ be a smooth projective resolution, and write $g:A\rat Z'$ for the induced rational map. Put $\T(Z')=0$ if $d\le1$.

\begin{proposition}\label{prop:diag}
Under these hypotheses,
\begin{equation}\label{eq:decomp}
                 \HH(A)=\A(A)\oplus g^\star\T(Z'),
                 \qquad \U(A)=g^\star\T(Z').
\end{equation}
For every smooth prime divisor $i:S\hookrightarrow A$ the map $g$ is defined at its generic point, and for every $t\in\T(Z')$ we have
\begin{equation}\label{eq:natural}
               i^*g^\star t=(g|_S)^\star t \ \in\ \T(S).
\end{equation}
\end{proposition}
\begin{proof}
We first produce a relation between zero-cycles over $k(A)$. We then express its two sides by correspondences on $A\times A$. The restriction statement will require an additional argument with curves on $A$.

\medskip\noindent\emph{Step 1. The geometric generic fibre.}
Let $W$ be the normalization of the closure of the common graph in $A\times V\times Z'$. Its projections give morphisms
\[
 A\xleftarrow{\ b\ }W\xrightarrow{\ c\ }V,\qquad
 u:W\longrightarrow Z',\qquad ru=fc.
\]
The maps $b$ and $c$ are projective and birational. We use $W$ for its points and cycles. All subsequent products of correspondences take place on smooth varieties.

Set $F=k(Z)=k(Z')$, $L=k(W)=k(A)$ and $X_F=W\times_{Z'}\Spec F$. This generic fibre is integral and normal, as is seen by localizing on $W$. Since $c_*\OO_W=\OO_V$ by normality and $f_*\OO_V=\OO_Z$, we have $H^0(X_F,\OO_{X_F})=F$ by passing to the generic point, where $r$ is an isomorphism. For a finite separable extension $F'/F$, the scheme $X_{F'}$ is normal by \'etale base change and connected since its ring of global functions is $F'$ by flat base change. Hence it is irreducible. The same holds topologically over $\overline F$, since irreducibility can be tested over all finite separable extensions and purely inseparable extensions induce universal homeomorphisms. This argument does not require geometric reducedness.

To prove rational chain connectedness, extend the \emph{whole diagram over $k$} to $\overline F$. The morphism $\Spec\overline F\to Z$ through its generic point defines a closed $\overline F$-point $z$ of $Z_{\overline F}$. The threefolds $W_{\overline F}$ and $V_{\overline F}$ obtained by extending $k$ are normal, as $k$ is algebraically closed. A log resolution of $(V,\Delta)$ over $k$ exists in dimension three \cite{CP,GNT}. Its base change has the same discrepancies and simple normal crossings, so the extended pair is klt. Relative ampleness persists, and flat base change gives $(f_{\overline F})_*\OO_{V_{\overline F}}=\OO_{Z_{\overline F}}$. Theorem~4.1 of \cite{GNT} therefore makes the fibre over $z$ rationally chain connected. By Theorem~4.8 of the same paper its inverse image under $c_{\overline F}$ is rationally chain connected as well. Both theorems apply over the perfect field $\overline F$ of characteristic $p>5$. The inverse image is precisely $X_{\overline F}=X_F\times_F\overline F$, since $r$ is an isomorphism above $z$. In particular we have made no smoothness assumption about $X_F$ over the possibly imperfect field $F$.

\medskip\noindent\emph{Step 2. Choosing the multisection and proving the generic relation.}
By \cite[Definition 4.5]{GNT} a family of connected curves with rational geometric components has a dominant two-point evaluation map to $X_{\overline F}\times_{\overline F}X_{\overline F}$. Chevalley's theorem gives a nonempty open $\Omega$ in its image. For any algebraically closed extension of $\overline F$, a pair with values in $\Omega$ lifts to the family over that extension, since the fibre of the evaluation map is nonempty and of finite type. The two points are rationally equivalent on the fibre variety $X_{\overline F}$ after this extension. Indeed along a chain joining the marked points, each rational component contributes the pushforward of a difference of points on its normalization $\PP^1$. The contributions at successive meeting points cancel.

The second projection of $\Omega$ is a nonempty open $\Omega_2$ of $X_{\overline F}$, since projection over a field is flat and locally of finite presentation. For every geometric point $y$ of $\Omega_2$ defined over $\overline F$, the slice $\Omega_y$ in the first factor is nonempty open, hence dense. We need this for all geometric points over a single closed point of $X_F$. The projection $X_{\overline F}\to X_F$ is integral and therefore closed. The image of the complement of $\Omega_2$ misses the generic point of $X_F$. Indeed any point above that generic point is itself generic by incomparability for integral extensions and the irreducibility proved in Step~1. We may thus choose a closed point $P$ in the nonempty open complement of this image in $X_F$. Its residue field has finite degree $m=[\kappa(P):F]$. Let $D$ be its reduced closure in $W$. Then $D$ is integral of dimension $d$, and $u|_D$ is generically finite of degree $m$ over $Z'$.

Write $\xi\in X_F(L)$ for the point given by the generic point of $W$. Choose an embedding $\overline F\hookrightarrow\overline L$ over $F$. The $\overline L$-point $\xi_{\overline L}$ lies over the generic point of $X_{\overline F}$ by the same incomparability argument. Consequently $(\xi_{\overline L},y)$ belongs to $\Omega$ for every geometric point $y$ over $P$. The pullback of $[P]$ to $\overline L$ is the sum of these points with their local lengths, whose sum is $m$. The preceding rational equivalences yield
\[
  m[\xi_{\overline L}]=[P_{\overline L}]
       \quad\text{in }\CH_0(X_F\times_F\overline L).
\]
Only finitely many curves, maps and functions occur in this equivalence. They descend, together with the relation, to a finite extension $L'/L$ inside $\overline L$. Pushforward back to $L$ multiplies the original difference by $[L':L]$, including its inseparable degree. With rational coefficients we obtain
\begin{equation}\label{eq:fibzero}
 m[\xi]=[P_L]\quad\text{in }\CH_0(X_F\times_F L)_{\Q}.
\end{equation}
This choice of $P$ uses a nonempty open of a variety over $F$ and does not require any uncountability hypothesis.

\medskip\noindent\emph{Step 3. Passing from the generic relation to a correspondence.}
The map $X_F\times_F L\to W\times_k L$ is the inclusion of the fibre over the $L$-point of $Z'$ defined by $F\hookrightarrow L$. Composing with $b_L$ gives a proper map to $A_L=A\times_k L$. Its pushforward sends $[\xi]$ to the class of the generic $L$-point $\eta$ of $A$. To describe the image of $[P_L]$, put
\[
 G=[G_g]\in\CH^d(A\times Z')_{\Q},
 \qquad M=(u,b)_*[D]\in\CH^3(Z'\times A)_{\Q}.
\]
On $A\times Z'\times A$ use subscripts for the projections to two of the factors, and define
\[
 \Gamma=(\pr_{13})_*
       \bigl(\pr_{12}^*G\cdot\pr_{23}^*M\bigr)
       \in\CH^3(A\times A)_{\Q}.
\]
The product has codimension $d+3$, and projection removes $d$. At the generic point of the first factor, $G$ restricts to the point of $Z'_L$ just described. Intersecting with its pullback amounts to taking the fibre of $M$ there. To see the multiplicities, shrink $Z'$ so that $D$ and the image of $(u,b)|_D$ are finite flat over this open. The point in question lies above the generic point of $Z'$. Over this open the intersection with the fibre has no higher Tor terms by flatness. Proper pushforward from $D$ commutes with taking that fibre, so the resulting zero-cycle on $A_L$ is the pushforward of $[P_L]$. This also explains why ramification or inseparability does not change the coefficient $m$.

It follows from \eqref{eq:fibzero} that $m[\Delta_A]-\Gamma$ restricts to zero in $\CH_0(A_L)_{\Q}$. A rational equivalence at the generic point of the first factor extends to $O\times A$ for some dense open $O\subset A$. Indeed the finitely many cycles and rational functions in the relation extend by closure, and the remaining vertical terms disappear after shrinking $O$. By localization for Chow groups this gives the relative form of the decomposition of the diagonal \cite{BS}
\[
 m[\Delta_A]=\Gamma+R\quad\text{in }\CH^3(A\times A)_{\Q},
 \qquad \supp R\subset (A\setminus O)\times A
\]
for a representative $R$ supported over the excluded subset of the first factor.

\medskip\noindent\emph{Step 4. The effect on degree-two cohomology.}
For $\alpha\in\HH(A)$, the class $M^\star\alpha$ belongs to $\HH(Z')$, since the cycle $M$ has codimension three and the input variety $A$ has dimension three. By projection and base change the action of $\Gamma$ is
\[
 \Gamma^\star\alpha
 =(\pr_1)_*\bigl(\pr_{12}^*\operatorname{cl}(G)
       \cup\pr_{23}^*\operatorname{cl}(M)\cup\pr_3^*\alpha\bigr)
 =g^\star(M^\star\alpha).
\]
In the middle expression the projections are from the triple product. Integrating first along the last factor gives the pullback of $M^\star\alpha$ from $Z'$, then integrating along $Z'$ gives the last equality. The term $R^\star\alpha$ vanishes on $O$ by its support on the output side. Hence \eqref{eq:fibsupport} yields
\begin{equation}\label{eq:ch}
                m\alpha-g^\star(M^\star\alpha)\ \in\ \A(A).
\end{equation}
Division by $m$ is legitimate in $\Ql$. Since $g^\star$ sends divisor classes to divisor classes, we get
\[
                \HH(A)=\A(A)+g^\star\T(Z').
\]
Here $\HH(Z')=0$ for $d=0$, and $\HH(Z')$ is generated by a point class for $d=1$. These cases already give \eqref{eq:decomp}, and \eqref{eq:natural} is vacuous.

\medskip\noindent\emph{Step 5. Orthogonality and restriction to an arbitrary prime divisor.}
Suppose $d=2$. For an integral curve $C\subset A$ and $t\in\T(Z')$, transposition gives
\[
 \tr_A(g^\star t\cup[C])=\tr_{Z'}(t\cup g_\star[C])=0,
\]
where $[C]$ here denotes its cohomology class. The last equality holds because $g_\star[C]$ is a divisor class. Thus $g^\star t$ annihilates all curves on $A$, in particular the classes $h_A\cup a$ for $a\in\A(A)$. Consequently $g^\star\T(Z')\subset\U(A)$. The sum from Step~4 is direct since $\A(A)\cap\U(A)=0$, and projecting it onto $\U(A)$ gives \eqref{eq:decomp}.

Finally the local ring of $A$ at the generic point of $S$ is a DVR. Properness of $Z'$ extends $g$ over this ring and finite presentation spreads the extension to an open neighbourhood of that point. Hence $g|_S$ is a rational map and the two sides of \eqref{eq:natural} agree on a dense open of $S$. For any divisor class $a$ on $S$,
\[
 (i^*g^\star t,a)_S=\tr_A(g^\star t\cup i_*a)=0,
\]
since $i_*a$ is a linear combination of curve classes. The right side of \eqref{eq:natural} belongs to $\T(S)$ by transposition for surface correspondences. Both sides therefore belong to $\T(S)$ and their difference lies in $\A(S)$ by \eqref{eq:fibsupport}. This proves \eqref{eq:natural} on the original complete surface.
\end{proof}

\section{A vertical minimal model program}\label{sec:mmp}

\subsection{The base ring and the divisor to be contracted}

Let $R$ be the completion of the strict henselization of the ring of
integers after \textup{(SS)}. It is a complete excellent discrete valuation
ring of mixed characteristic $(0,p)$ with residue field
$k=\overline{\F}_p$. Fix a uniformizer $\pi$ of the original ring. It
remains a uniformizer of $R$. We put $\cX_0=\cX_R$. The strictly
semistable local charts remain of the form
$x_1\cdots x_b=\pi$ in \'etale coordinates. In particular $\cX_0$ is
regular, and the fibre over the closed point is precisely the geometric
special fibre used in Section~\ref{sec:pair}. After splitting the
components, the extension has ramification index one at their generic
points. Formation of the relative dualizing line bundle on these charts
commutes with the flat base change. Thus the orders in
\eqref{eq:height} and all the spaces on which $\rho$ is computed are
unchanged.

We carry out every birational operation over this one ring. This allows
us to work with the individual geometric components without assuming
that $\Q$-factoriality of an intermediate model survives further base
change. The weight spectral sequence remains the one over the finite
extension of $K$ in \textup{(SS)}. No weight argument over the fraction
field of $R$ will be used.

Write $P_i$ for the set of indices of components surviving at stage
$i$. Thus $P_0=I$, whereas $I_0$ denotes the minimum set in
\eqref{eq:height}. Denote the transform of the
component indexed by $v\in P_i$ by $A_{v,i}$. Put
\[
 Y_i=\dir_{\cX_i}(\pi),\qquad
 L_i=K_{\cX_i/R}+Y_i,\qquad D_i=\sum_{v\in P_i}a_v A_{v,i}.
\]
The canonical divisor of the base is trivial. We choose compatible
canonical divisors on birational models when comparing discrepancies.

\begin{proposition}\label{prop:mmp}
There is a finite sequence of divisorial contractions and flips of
projective models over $R$,
\[
 \cX_0 \dashrightarrow \cX_1 \dashrightarrow \cdots
                   \dashrightarrow \cX_m ,
\]
with the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The model $\cX_i$ is $\Q$-factorial,
$Y_i=\sum_{v\in P_i}A_{v,i}$ is reduced, and
$(\cX_i,Y_i)$ is divisorial log terminal \textup{(dlt)}.
\item $L_i\simq D_i$ at every stage.
\item Each step is $L_i$-negative and an isomorphism on the generic
fibre. Every divisorial contraction removes exactly one component,
whose coefficient $a_v$ is positive.
\end{enumerate}
One has $P_m=I_0$ and $L_m\simq0$.
\end{proposition}

\begin{proof}
We use the published numbering of Hacon--Witaszek \cite{HW}.
Their Theorem~5.1 on general programs over discrete valuation rings
has an extra hypothesis on log resolutions. For the particular divisor
$D_i$ the two signs in \eqref{eq:signs} below allow us to apply their
contraction and flip results in \S4 at every step. We give the induction
to make explicit where this special feature enters.

\medskip\noindent\textit{The relative cone.}
The initial assertions follow from regularity, strict normal crossings
and \eqref{eq:height}. Assume (a) and (b) at stage $i$. For
$v\in P_i$ let $j_v:V_v\to\cX_i$ be the normalization of $A_{v,i}$
followed by its inclusion. It is finite. By dlt adjunction
\cite[Lemmas 2.1 and 2.2]{HW},
\[
 K_{V_v}+\Delta_v\simq j_v^*L_i
\]
for a projective dlt threefold pair over $k$. We will determine the
different $\Delta_v$ explicitly in \eqref{eq:adj}. At present only the
cone theorem for a log canonical threefold is needed. In particular
$V_v$ need not be $\Q$-factorial.

Let $H$ be a relatively ample Cartier divisor and write
$\overline{\mathrm{NE}}$ for the closed cone of effective curve
classes. The slice of $\overline{\mathrm{NE}}(\cX_i/R)$ at $H=1$
is the convex hull of the images under $j_{v*}$ of the slices
\[
 \{\gamma\in\overline{\mathrm{NE}}(V_v)
                    \mid j_v^*H\cdot\gamma=1\}.
\]
Indeed, each closed integral curve contracted over $R$ lies in the
special fibre. A component of its inverse image on the normalization
of a component containing it maps onto the curve with positive
finite degree. If one tests also on curves in the generic fibre,
their closures are flat over the DVR and the degrees of line
bundles specialize to the degrees on the special fibre cycles.
The spaces of numerical classes here are finite dimensional, since
the restrictions to the finitely many $V_v$ detect relative numerical
equivalence of divisors. Each displayed slice is compact by ampleness
of $j_v^*H$. The convex hull of the finite union of their images
is therefore compact, which accounts for passage to the closed cone.

An extreme point of the relative slice is in one of the images,
and its inverse image in that component slice is a nonempty compact
face. Taking an extreme point of that face lifts the ray to an
extremal ray upstairs. The projection formula preserves the sign of
$L_i$ under this lift. By \cite[Theorem 1.7]{Waldron}, the negative
extremal rays are consequently generated by classes of curves from
a countable collection. For every rational $\delta>0$, only finitely
many of them satisfy $(L_i+\delta H)\cdot r<0$, by applying the same
theorem with $\delta j_v^*H$ on each $V_v$. As the compact slice is
the convex hull of its extreme points, this gives both the generation
and the nonaccumulation required by \cite[Proposition 4.5]{HW}.

\medskip\noindent\textit{The two signs and the contraction.}
If $L_i$ is not relatively nef, choose a negative extremal ray $r$,
using the same letter for any positive generator in intersection
formulas. By (b) and principality of the fibre,
\begin{equation}\label{eq:signs}
 \sum_{v\in P_i} a_v (A_{v,i}\cdot r)<0,\qquad
 \sum_{v\in P_i} A_{v,i}\cdot r=0 .
\end{equation}
All $a_v$ are nonnegative. The first inequality gives a component
$E=A_{v,i}$ with $a_v>0$ and $E\cdot r<0$. The second equality gives a
different component $F$ with $F\cdot r>0$. These are coefficient-one
components of $Y_i$, independently of their coefficients in $D_i$.

Apply \cite[Proposition 4.5]{HW} with $S=E$ and $B=Y_i-E$.
We obtain a projective contraction $f_i:\cX_i\to Z_i$ over $R$ onto
a normal projective $R$-scheme with
$(f_i)_*\OO_{\cX_i}=\OO_{Z_i}$ and relative Picard number one.
In the construction of the supporting divisor in that proposition,
all boundary perturbations can be taken vertical. Its restriction
to the generic fibre is thus the sum of a rationally trivial class
and an ample class, since $K_X\simq0$. The contraction there is
finite, hence an isomorphism by the equality of structure sheaves.
In particular $f_i$ is birational.

Every contracted curve lies in $E$, since an effective
$\Q$-Cartier divisor has nonnegative degree on a curve outside its
support. The exceptional locus is covered by contracted curves.
Indeed a proper birational contraction to a normal scheme is an
isomorphism over its quasi-finite locus on the base, and a connected
positive-dimensional projective fibre has no isolated points.
It follows that $\operatorname{Exc}(f_i)\subset E$. If $f_i$ is
divisorial this locus is exactly $E$, and we put $\cX_{i+1}=Z_i$.
Otherwise $f_i$ is small. The boundary has standard coefficients,
the residue characteristic is $p>5$, and the two components $E,F$
have the required signs. Thus \cite[Theorem 4.3]{HW} gives the flip
\[
 \cX_i \xrightarrow{\ f_i\ } Z_i
                  \xleftarrow{\ f_i^+\ } \cX_{i+1}.
\]
Here $-L_i$ is $f_i$-ample and $L_{i+1}$ is $f_i^+$-ample.

\medskip\noindent\textit{Descent of divisors and preservation of
$\Q$-factoriality.}
We specify the descent used in passing to the next model. If $M$ is
a rational Cartier divisor on $\cX_i$ with $M\cdot r=0$, there is a
rational Cartier divisor $M_Z$ on $Z_i$ such that
\begin{equation}\label{eq:vertical-descent}
                        M\simq f_i^*M_Z.
\end{equation}
To see this, use the construction in the proof of
\cite[Proposition 4.5]{HW}. There the initial nef supporting divisor
$P$ is perturbed to $P+\epsilon(E+A)$, with $A$ ample over $R$ and
$(E+A)\cdot r=0$. Such an $A$ can be obtained by rescaling an ample
divisor since the ray is generated by a curve. For small rational
$\delta>0$, $A+\delta M$ is also ample over $R$ and has the same
degree on $r$. For a common sufficiently small rational $\epsilon>0$
the proof of the proposition gives semiample supporting divisors
\[
 P+\epsilon(E+A),\qquad P+\epsilon(E+A+\delta M)
\]
with the same null ray. The two Stein contractions agree. In fact
they contract the same curves, so each is constant on the connected
fibres of the other. This follows by intersecting a projective fibre
with ample sections if its image has positive dimension. The equality
of the direct images of the structure sheaves with the structure
sheaves of the targets then gives factorization in both directions.
Taking the difference of the two pullbacks and dividing by
$\epsilon\delta$ proves \eqref{eq:vertical-descent}.

In the divisorial case, let $B$ be any Weil divisor on $Z_i$.
Its strict transform $\widetilde B$ on $\cX_i$ is $\Q$-Cartier.
The rational divisor
\[
 \widetilde B-\frac{\widetilde B\cdot r}{E\cdot r}\,E
\]
has degree zero on $r$. Apply \eqref{eq:vertical-descent} and push
forward. The correction disappears, so $B$ is rationally linearly
equivalent to a rational Cartier divisor and hence is $\Q$-Cartier.
In the flipping case, start with any Weil divisor $B^+$ on
$\cX_{i+1}$, and let $B$ denote its transform on $\cX_i$.
Set $b=(B\cdot r)/(L_i\cdot r)$. Descent for $B-bL_i$ gives
\[
 B^+-bL_{i+1}\simq (f_i^+)^*M_Z,
\]
since both contractions are small and equality up to a principal
divisor is checked in codimension one. The right side and
$L_{i+1}$ are $\Q$-Cartier, giving the desired conclusion.

\medskip\noindent\textit{The unchanged locus and discrepancies.}
For a flip the open subsets of $Z_i$ over which the two morphisms
are isomorphisms agree. On an open where either morphism is an
isomorphism the common pushforward of the log canonical divisors is
$\Q$-Cartier. Its pullback on the opposite side equals the log
canonical divisor there by smallness. Any contracted curve would
then have degree zero, contrary to the strict sign of that divisor.
In particular the flip preserves the generic fibre.

For a divisorial contraction one has
\[
 L_i=f_i^*L_{i+1}+cE,\qquad c=\frac{L_i\cdot r}{E\cdot r}>0.
\]
The log discrepancy of a divisorial valuation increases by
$c\,\operatorname{ord}(E)$, where the order is taken at that
valuation. This increase is strict if the target centre lies in
$f_i(E)$, since the inverse image of this set is supported on $E$.

For a flip, let $\nu$ be a divisorial valuation of the common
function field. Work over an affine neighbourhood of its centre on
$Z_i$. Take $n>0$ sufficiently divisible so that $nL_i,nL_{i+1}$
are Cartier and $-nL_i$ is generated there. Choose a section,
represented by a rational function $s$, such that
$B_s=\dir(s)-nL_i$ avoids the generic point of the source centre
of $\nu$. Its transform $B_s^+=\dir(s)-nL_{i+1}$ is effective by
smallness. The change of log discrepancy is
\[
 a_\nu(\cX_{i+1},Y_{i+1})-a_\nu(\cX_i,Y_i)
       =\frac{\nu(B_s^+)-\nu(B_s)}{n}
       =\frac{\nu(B_s^+)}{n}\ge0.
\]
Here $a_\nu$ denotes log discrepancy, distinct from the vertical
orders $a_v$. Every curve contracted by $f_i^+$ has negative degree
against $B_s^+$, so the flipped locus is contained in its support.
The increase is therefore strict when the target centre lies in
that locus.

In either case the new pair is log canonical. Every centre of log
discrepancy zero has generic point in the unchanged locus, where it
is a centre for the previous dlt pair. The common simple normal
crossings open thus contains the generic point of every such centre.
This is the dlt condition. All prime divisors on the new model come
from the preceding one. Their orders of $\pi$ are unchanged, so the
fibre stays reduced. Pushing forward the relation $L_i\simq D_i$
gives (b) at the next stage. This completes the induction.

\medskip\noindent\textit{Termination and the surviving components.}
There can be only finitely many divisorial contractions because each
removes one component and none is extracted. In an infinite remaining
sequence of flips both the flipping and the flipped loci would be
contained in the respective reduced special fibres. This contradicts
\cite[Theorem 2.14]{HW}, applied to the four-dimensional dlt pairs
over $\Spec R$. We therefore reach a relatively nef $L_m$.

We have already shown $I_0\subset P_m$. The special fibre is connected.
Indeed the generic fibre is proper and geometrically integral, so the
finite algebra in Stein factorization is a subalgebra of the fraction
field of $R$ integral over $R$ and hence equals $R$. If
$a=\max_{v\in P_m}a_v>0$, the union of the components of coefficient
$a$ is a proper nonempty closed subset of the fibre. By connectedness
some such component $A$ meets one of smaller coefficient. The
effective rational Cartier divisor
\[
           aY_m-D_m=\sum_{v\in P_m}(a-a_v)A_{v,m}
\]
does not contain $A$ and has nonempty intersection with it. Its
pullback to $A^\nu$ is consequently effective and nonzero. Its
degree against the square of an ample class there is positive.
Since $Y_m$ is principal this says that the pullback of $D_m$ has
negative degree on an effective curve class, contradicting nefness.
Thus $D_m=0$, as required.
\end{proof}

\subsection{Adjunction and the double surfaces}

Let $A_{v,i}$ be a component on any of the models of
Proposition~\ref{prop:mmp}. Write $j:V\to\cX_i$ for its normalization
followed by the inclusion. A double surface on $\cX_i$ means an
irreducible component of the intersection of two distinct components
of $Y_i$, endowed with its reduced structure. Each such intersection,
when nonempty, has pure codimension one on either component, as follows
by restricting a Cartier multiple of the other. For a surface $S$
incident to $A_{v,i}$ write $S_V$ for the corresponding prime on $V$.
The generic point is in the simple normal crossings locus by dlt
adjunction \cite[Lemma 2.2]{HW}.

We claim that the full adjunction formula is
\begin{equation}\label{eq:adj}
 K_V+D_V\simq j^* L_i,\qquad
 D_V=\sum_{w\in P_i\setminus\{v\}} j^*A_{w,i}
     =\sum_{S\ \text{incident to }A_{v,i}}S_V .
\end{equation}
In particular the different has no fractional part. To check this
it suffices to examine the codimension-one points of $V$.
Over the generic point of a double surface there are two transverse
components, each of multiplicity one, so the different has coefficient
one. At any remaining codimension-one point the component $A_{v,i}$
is locally the Cartier divisor cut out by $\pi$. It is normal at
that point by \cite[Lemma 2.2]{HW}. Hence the ambient local ring
$B$ has dimension two and $B/(\pi)$ is a discrete valuation ring.
The maximal ideal of $B$ is generated by $\pi$ and a lift of a
uniformizer of the quotient. Thus $B$ is regular and ordinary Cartier
adjunction contributes zero there. Finiteness of normalization
ensures that these tests exhaust the codimension-one points.
This proves \eqref{eq:adj}.

The pair $(V,D_V)$ is dlt. The individual pullbacks in the middle
expression of \eqref{eq:adj} are $\Q$-Cartier, so their sum is
$\Q$-Cartier, and hence $K_V$ is $\Q$-Cartier. For
$0<\epsilon\le1$ rational, $(V,(1-\epsilon)D_V)$ is klt. Indeed,
a valuation centred in the support of $D_V$ gains the strictly
positive discrepancy $\epsilon\operatorname{ord}(D_V)$, and away
from this support the dlt pair is already klt.

\medskip\noindent\textit{Tracking original surfaces.}
At stage zero we follow each original $S_e$ separately, even if
several surfaces join the same two components. At a step
$\cX_i\dashrightarrow\cX_{i+1}$ continue following its transform
$S$ precisely when its generic point lies in the common isomorphism
open of the step. In this case its new transform has the same function
field and is a double surface on the same two transformed components.
The corresponding valuations on the function fields of the two
components are unchanged. No newly formed double surface is added
to this list.

For a flip, the complement of the common open on the source is the
exceptional locus of the small contraction, by the proof of
Proposition~\ref{prop:mmp}. Its dimension is at most two. A surface
contained in this locus is an irreducible component of it and maps to
dimension at most one. Indeed, through a general closed point of that
surface outside the other components there passes a contracted curve,
necessarily in the surface. For a divisorial step the complement is
$E$. A double surface contained in $E$ must be incident to $E$, since
a third component cannot contain the generic point of a double
stratum in the simple normal crossings locus. In this case its image
may have dimension two. We treat these possibilities separately.

\begin{lemma}\label{lem:lost}
If a tracked surface $S$ maps to dimension at most one under $f_i$,
including the contracting side of a flip, the original surface $S_e$
has $\T(S_e)=0$.
\end{lemma}
\begin{proof}
Choose one of the incident components and apply \eqref{eq:adj} on
its normalization $V$. We give the second adjunction on a small
$\Q$-factorialization, since the first adjunction did not give
$\Q$-factoriality of $V$. By the klt assertion above and
\cite[Theorem 2.14]{GNT} there is a projective small birational
morphism $q:\widehat V\to V$ with $\widehat V$ $\Q$-factorial.
Write $\widehat D$ for the strict transform of $D_V$. Smallness gives
\[
 K_{\widehat V}+\widehat D=q^*(K_V+D_V).
\]
The map $q$ is an isomorphism over the regular locus of $V$. In
fact a relatively ample Cartier divisor on $\widehat V$ is there the
pullback of its pushforward, by local factoriality and smallness,
so there is no contracted curve over this locus. In particular $q$
is an isomorphism over the simple normal crossings open containing
the generic points of all log canonical centres on $V$. Crepancy
then implies that $(\widehat V,\widehat D)$ is dlt.

Let $T$ be the normalization of the strict transform of $S_V$ on
$\widehat V$. The induced map $\lambda:T\to S$ is proper birational,
since the first normalization is an isomorphism at the generic point
of the double stratum. Applying \cite[Lemma 2.2]{HW} to
$(\widehat V,\widehat D)$ gives
\[
 K_T+\Theta\simq \lambda^*(L_i|_S),\qquad \Theta\ge0.
\]
Here $L_i|_S$ denotes the restriction of a rational Cartier class.
Its negative is ample relative to $S\to f_i(S)$.
Let $b:\widetilde S\to T$ be a smooth projective resolution, put
$d=\lambda b$ and let $\widetilde\Theta$ be the strict transform.
For some $b$-exceptional rational divisor $B$ we have
\[
 K_{\widetilde S}+\widetilde\Theta
                \simq d^*(L_i|_S)+B .
\]

If $f_i(S)$ is a point, take $H=d^*H_S$ for an ample divisor $H_S$
on $S$. By the projection formula
$d^*(L_i|_S)\cdot H=(L_i|_S)\cdot H_S<0$.
If $f_i(S)$ is a curve, take $H$ to be the pullback of a very ample
divisor on the image curve. A general member cuts out a nonempty
sum of fibres on $\widetilde S$. Each of its components mapping to
a curve on $S$ has strictly negative degree against $d^*(L_i|_S)$,
and the other components have degree zero. At least one component
maps to a curve because $d$ is birational. Thus the same strict
inequality holds in this case as well. This argument allows
inseparable maps and fibre multiplicities.

In both cases $H$ is nef and $B\cdot H=0$, since $H$ is pulled back
from $T$. We obtain
\[
 K_{\widetilde S}\cdot H
   =d^*(L_i|_S)\cdot H-\widetilde\Theta\cdot H<0 .
\]
An effective pluricanonical divisor would have nonnegative degree
against $H$, hence $\kappa(\widetilde S)=-\infty$.
By \cite[Theorem 4.4]{Li} the surface is birational to a product
$\PP^1\times C_0$ with $C_0$ a smooth projective curve. In degree two
both summands of the projective bundle formula for this product
are divisor classes. The original smooth $S_e$ is birational to
$\widetilde S$, so Lemma~\ref{lem:surf}(b) gives $\T(S_e)=0$.
\end{proof}

\subsection{Exceptional components over a surface}

\begin{lemma}\label{lem:exception}
Suppose a divisorial step removes $E=A_{v,i}$. Put $V=E^\nu$
and let $Z$ be the base of the Stein factorization of the induced
map to the reduced centre $W=f_i(E)_{\mathrm{red}}$,
\[
                     V\xrightarrow{f} Z\xrightarrow{\tau} W.
\]
Then $Z$ is normal, $\dim Z\le2$, and
Proposition~\ref{prop:diag} applies to the original $A_v$ via this
fibration. If $\dim Z=2$, exactly one prime of $D_V$ dominates $Z$,
and its degree over $Z$ is one.
\end{lemma}
\begin{proof}
The centre has codimension at least two on the normal fourfold $Z_i$.
The morphism $\tau$ is finite and surjective, so
$\dim Z=\dim W\le2$. Normality of $V$ implies normality of $Z$.
Indeed on each affine open of $W$ the ring defining the Stein
factor consists of the regular functions on its inverse image in
$V$, an integrally closed domain. Also $f_*\OO_V=\OO_Z$.
All maps are projective. The component $V$ is birational to $A_v$
because no earlier step modified its generic point.

By \eqref{eq:adj} the divisor $-(K_V+D_V)$ is $f$-ample. This follows
by finite pullback of the relatively ample class $-L_i|_E$ and
passage to the Stein base. For all sufficiently small rational
$\epsilon>0$ the class $-(K_V+(1-\epsilon)D_V)$ remains $f$-ample
by openness of ampleness. The perturbed pair is klt, so every
hypothesis of Proposition~\ref{prop:diag} is now verified, including
when $\dim Z\le1$.

Assume $\dim Z=2$ and write $M=k(Z)$. The component $F$ from
\eqref{eq:signs} is $f_i$-ample since the contraction has relative
Picard number one and $F\cdot r>0$. Its effective restriction to $V$
is supported on $D_V$. If this restriction had no prime dominating
$Z$, it would vanish on the generic fibre, contradicting positivity
of its degree there. Thus at least one prime of $D_V$ is horizontal.

Let $C=V\times_Z\Spec M$ be the generic fibre. Localization on
affine charts gives an integral normal projective curve, hence a
regular curve. We have $H^0(C,\OO_C)=M$ by localization of
$f_*\OO_V=\OO_Z$. We now check that the restriction of $K_V$ has
degree $\deg\omega_{C/M}$ even though $M$ may be imperfect.
The singular locus of $V$ has dimension at most one. Removing its
closed image and the singular locus of $Z$ leaves a nonempty smooth
open $U\subset Z$ with $V_U=f^{-1}(U)$ smooth over $k$.
The graph of $f|_{V_U}$ in $V_U\times_k U$ is a regular embedding
of codimension two with conormal bundle $f^*\Omega^1_{U/k}$, since
it is a section of the smooth projection to $V_U$. Localizing the
second factor at the generic point of $U$ preserves this regular
embedding. Adjunction in the smooth $M$-scheme $V_U\times_k\Spec M$
therefore gives
\[
 \omega_{C/M}\simeq
       (\omega_{V_U/k}\otimes f^*\omega_{U/k}^{-1})|_C .
\]
The factor from $U$ is a one-dimensional $M$-vector space tensored
with $\OO_C$ and has degree zero. This computation uses no geometric
smoothness of the generic fibre.

Set $p_a(C)=\dim_M H^1(C,\OO_C)$. Riemann--Roch and duality give
$\deg\omega_{C/M}=2p_a(C)-2$. Every horizontal prime of the reduced
divisor $D_V$ yields a closed point of $C$ with coefficient one,
since the local ring at that prime is unchanged on passing to the
generic fibre. The degree of the point is the full residue field
degree. All vertical primes disappear. Consequently
\begin{equation}\label{eq:excdeg}
 0>\deg(K_C+D_V|_C)
   = 2p_a(C)-2+\sum_{S_V\ {\rm horizontal}}[k(S_V):M] .
\end{equation}
The sum is a positive integer. Since $p_a(C)\ge0$, the strict
inequality forces $p_a(C)=0$ and the sum to equal one. This gives
a single horizontal prime with function field $M$. The argument
gives degree one over the Stein base $Z$ without any restriction
on the degree of $\tau:Z\to W$.
\end{proof}

For later use, suppose the step removes a tracked incidence with
$\T(S_e)\ne0$. Lemma~\ref{lem:lost} forces its image to have
dimension two. Finiteness of $\tau$ then forces the corresponding
prime on $V$ to dominate $Z$. By Lemma~\ref{lem:exception} it is the
unique such prime. In particular, at most one tracked surface with
nonzero transcendental part can be lost in the step. Its rational
map from the original $S_e$ to a smooth model of $Z$ is birational,
since the tracking procedure preserves the function field. The
converse need not be assumed. The unique horizontal prime need not
appear among the tracked coordinates.

\section{The components of minimum order}\label{sec:min}

\subsection{The boundary on a surviving component}
Assume $|I_0|\ge 2$ and fix $v\in I_0$. Denote the normalization of
$A_{v,m}\subset Y_m$ by $V$. The maps of Section~\ref{sec:mmp}
identify the function fields of $A_v$, $A_{v,m}$ and $V$. The
threefold $A_v$ will remain our smooth projective model for cohomology.
We use $V$ to construct a rational map on $A_v$ and to determine its
degrees along the double surfaces.

By Proposition~\ref{prop:mmp} and \eqref{eq:adj},
\begin{equation}\label{eq:logCY}
             K_V+D_V\simq0,\qquad D_V\ne0,\qquad
             D_V\ \text{reduced}.
\end{equation}
Here is the reason for the middle assertion. Since $Y_m$ is connected
and reducible, there is a $w\ne v$ such that $A_{w,m}$ meets $A_{v,m}$.
A positive Cartier multiple of $A_{w,m}$ pulls back to an effective
Cartier divisor on $V$. The pullback section vanishes somewhere by
surjectivity of the normalization and is nonzero at the generic point.
Its zero locus therefore has a component of codimension one.
By \eqref{eq:adj} this gives a prime of $D_V$. The same adjunction
formula gives $\Q$-Cartierness of both $D_V$ and $K_V$, and the pair
$(V,D_V)$ is dlt. Decreasing the boundary to zero gives a klt
threefold $V$.

Consider the set $\mathcal E_v$ of original double surfaces incident to
$v$ which are still tracked on $Y_m$. For each $e\in\mathcal E_v$
there is a corresponding prime $P_{v,e}$ of $D_V$. Indeed, the fourfold
steps were isomorphisms at the generic point of this surface, and
normalization of $A_{v,m}$ is an isomorphism there by the simple normal
crossings description. In the common function field we have
\begin{equation}\label{eq:min-dvr}
            \OO_{A_v,\eta_{S_e}}=\OO_{V,\eta_{P_{v,e}}},
            \qquad k(S_e)=k(P_{v,e}).
\end{equation}
In particular distinct tracked surfaces give distinct primes, even if
they join the same two components. We will count degrees using
\emph{all} horizontal primes of the boundary, and record cohomology
only on the indices in $\mathcal E_v$.

\subsection{A Mori fibre space and its horizontal boundary}
The use of the threefold MMP for a disconnected anticanonical boundary
in \cite[Proposition~11.7]{CL} suggests considering the horizontal
part of $D_V$. We allow a connected boundary as well. A single
horizontal prime of degree two will give a different restriction
map from that associated with two primes of degree one.

Let $\epsilon_{ve}=-1$ when $v$ is the tail of $e$, and
$\epsilon_{ve}=1$ when $v$ is its head. These are the signs in
\eqref{eq:rho}. Write $i_e:S_e\hookrightarrow A_v$ for the inclusion
at this endpoint.

\begin{proposition}\label{prop:mori}
There is a birational model $V'$ of $V$ with a Mori fibre space
$f:V'\to Z$ such that the pushforward $D'$ of $D_V$ is reduced and
$K_{V'}+D'\simq0$. Proposition~\ref{prop:diag} applies to $A_v$ via
this fibration. In particular $\U(A_v)=0$ for $\dim Z\le1$. If
$\dim Z=2$, then
\begin{equation}\label{eq:degree}
          \sum_{J\subset D'\ {\rm horizontal}}[k(J):k(Z)]=2 ,
\end{equation}
where $J$ runs over prime components dominating $Z$.

For every subset $E\subseteq\mathcal E_v$, the image of the map
\[
       \U(A_v)\longrightarrow\bigoplus_{e\in E}\T(S_e),
       \qquad x\longmapsto(\epsilon_{ve}i_e^*x)_{e\in E}
\]
has one of the following four forms, with zero entries in all
coordinates outside those displayed.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The zero space.
\item The full space of one coordinate $\T(S_e)$.
\item The graph of a signed birational isometry between two coordinates.
\item The fixed space of a birational involution in one coordinate.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Construction of the fibration.}
The field $k=\overline{\F}_p$ is perfect of characteristic $p>5$.
Apply \cite[Theorem~2.14]{GNT} to $(V,0)$ to obtain a small projective
birational morphism $q:V_0\to V$ with $V_0$ $\Q$-factorial. Let $D^{(0)}$
be the strict transform of $D_V$. Choose canonical divisors using the
same rational top form on the common function field. Then
\[
       K_{V_0}=q^*K_V,\qquad
       K_{V_0}+D^{(0)}=q^*(K_V+D_V).
\]
Indeed the differences are supported on $q$-exceptional prime divisors
and there are none. The first equality identifies discrepancies over
the two varieties, so $(V_0,0)$ is klt. The second gives
$K_{V_0}\simq-D^{(0)}$, and $D^{(0)}$ is nonzero by smallness. If $H$ is an
ample Cartier divisor on $V_0$, then
\[
               K_{V_0}\cdot H^2=-D^{(0)}\cdot H^2<0 .
\]
Each prime in $D^{(0)}$ has positive $H$-degree. On the other hand
intersection with $H^2$ is nonnegative on the closed cone generated
by effective divisor classes, by linearity and continuity. Thus
$K_{V_0}$ is not pseudo-effective.

Apply \cite[Theorem~1.7]{BW} over $\Spec k$ to the $\Q$-factorial klt
pair $(V_0,0)$. This gives a sequence
\[
      V_0\dashrightarrow V_1\dashrightarrow\cdots
        \dashrightarrow V_s=V' \xrightarrow{\ f\ } Z
\]
of $K$-negative divisorial contractions and flips followed by a Mori
fibre space. In particular $V'$ is a projective klt threefold, $Z$
is normal and projective, $\dim Z<3$, $f_*\OO_{V'}=\OO_Z$ and
$-K_{V'}$ is $f$-ample. The MMP is run for the pair with zero boundary.
We keep track of $D^{(0)}$ separately.

To see exactly what happens to the log canonical relation, choose
$n>0$ and a rational function $\varphi$ such that
$n(K_{V_0}+D^{(0)})=\dir_{V_0}(\varphi)$. Every prime on the target of
a divisorial contraction is identified at its generic point with
its strict transform on the source. For a flip all primes correspond
in this way. Consequently the coefficient identity for $\varphi$
persists at every prime of each $V_j$, and
\[
       n(K_{V_j}+D^{(j)})=\dir_{V_j}(\varphi),
\]
where $D^{(j)}$ consists of the surviving transforms of the primes of
$D^{(0)}$, each with coefficient one. In particular $D'=D^{(s)}$ has the
asserted properties. This also proves that no prime removed at one
step can occur again as a prime at a later step.

Choose a smooth projective resolution $\mu:Z'\to Z$, the identity
in dimensions at most one. Let $g:A_v\rat Z'$ be the induced rational
map. The hypotheses of Proposition~\ref{prop:diag} hold for
$(V',0)\to Z$ since $-K_{V'}$ is relatively ample and $f$ is a
contraction. Thus
\begin{equation}\label{eq:min-restrict}
       \U(A_v)=g^\star\T(Z'),\qquad
       i_e^*g^\star t=(g|_{S_e})^\star t\in\T(S_e)
       \quad (t\in\T(Z')) .
\end{equation}
The second formula holds on \emph{every} original double surface
of $A_v$, including those no longer tracked on $Y_m$.
If $\dim Z\le1$ the first formula gives $\U(A_v)=0$, as required.

\medskip
\noindent\emph{Degree on the generic fibre.}
Assume $\dim Z=2$ and put $F=k(Z)$. The generic fibre
$C=V'\times_Z\Spec F$ is an integral projective curve.
Its local rings are localizations of those of $V'$, so $C$ is
normal and hence regular. Taking the generic stalk of
$f_*\OO_{V'}=\OO_Z$ gives $H^0(C,\OO_C)=F$.
The canonical bundle calculation in the proof of
Lemma~\ref{lem:exception} applies here as well. The singular locus
of $V'$ has dimension at most one, so we may shrink the base to
a smooth open over which the total space is smooth over $k$.
Adjunction for the graph, localized at the generic point of $Z$,
identifies $\OO_{V'}(K_{V'})|_C$ with $\omega_{C/F}$ up to a
one-dimensional $F$-factor. This computation works over the
possibly imperfect field $F$.

Put $b=\dim_F H^1(C,\OO_C)$. By duality and Riemann--Roch on
the regular proper curve $C$,
\[
     \deg\omega_{C/F}
       =\chi(\omega_{C/F})-\chi(\OO_C)=2b-2 .
\]
Relative ampleness of $-K_{V'}$ makes this degree negative. Hence
$b=0$ and $\deg\omega_{C/F}=-2$. In particular $C$ is a plane conic
by \cite[Tag 0C6L, Lemma~53.10.3]{Stacks}. In characteristic different
from two a quadratic form of rank two in three variables has an
$F$-rational singular point on its conic, given by the radical.
Rank one gives a double line. Regularity rules out both cases.
The degree argument does not require an $F$-rational point on $C$.

A vertical prime of $D'$ misses $C$. A horizontal prime $J$ gives
a closed point $x_J$ of $C$ with residue field $k(J)$, finite over
$F$ by the dimension formula. Its multiplicity in $D'|_C$ is one
because the local ring at $x_J$ is precisely the DVR of $V'$ at
$\eta_J$. Thus restricting the relation for $\varphi$ to $C$ and
taking degrees yields
\[
     0=\deg(K_C+D'|_C)
       =-2+\sum_{J\ {\rm horizontal}} [k(J):F].
\]
This proves \eqref{eq:degree}. The only partitions into positive
degrees are $1+1$ and $2$. In the second case the field extension
is separable since its inseparable degree is a power of $p>5$.
A separable quadratic extension is Galois with a unique nonidentity
automorphism.

\medskip
\noindent\emph{Centres of the original surfaces.}
For $e\in E$, let $R_e=\OO_{A_v,\eta_{S_e}}$ and let $\xi_e$ be the
centre of this valuation on $V'$. More explicitly, properness of $V'$
extends the map from the generic point of $\Spec R_e$ to a morphism
$\Spec R_e\to V'$, and $\xi_e$ is the image of the closed point.
By \eqref{eq:min-dvr} the centre on $V$ is the generic point of $P_{v,e}$.
If $P_{v,e}$ survives on $V'$, then $\xi_e$ is the generic point of its
transform $J_e$, and $k(S_e)=k(J_e)$. If $P_{v,e}$ is contracted, then
$\overline{\{\xi_e\}}$ has dimension at most one. Indeed, a centre
of codimension one would define the same DVR, since the local ring
at such a centre is a DVR dominated by $R_e$ in the same function
field. Tracing its prime backwards through the program would recover
a surviving prime over $P_{v,e}$, contrary to its contraction.

Write $r_e=g|_{S_e}:S_e\rat Z'$. To compare its image with that of
$\xi_e$, use properness of $Z'$ to extend $g$ over $\Spec R_e$.
The resulting map to $Z$ via $\mu$ agrees with the map through
$V'$ and $f$ at the generic point of $\Spec R_e$. Separatedness of
$Z$ makes the two maps equal on $\Spec R_e$, so
\[
                    \mu(r_e(\eta_{S_e}))=f(\xi_e).
\]
The only point of $Z'$ over the generic point of $Z$ is its generic
point. Consequently $r_e$ is dominant exactly when $P_{v,e}$ survives
as a horizontal prime. In that case the induced inclusion
$k(Z')\hookrightarrow k(S_e)$ is the inclusion $F\hookrightarrow
k(J_e)$, by the same equality on residue fields. If $P_{v,e}$ is contracted
or vertical, $r_e$ has image of dimension at most one and
$r_e^\star\T(Z')=0$ by Lemma~\ref{lem:surf}\textup{(a)}.

\medskip
\noindent\emph{The signed restriction map.}
By \eqref{eq:min-restrict} the image in the proposition is
\begin{equation}\label{eq:min-column}
       \left\{\bigl(\epsilon_{ve}r_e^\star t\bigr)_{e\in E}
                      \ \middle|\ t\in\T(Z')\right\}.
\end{equation}
The same $t$ occurs at every index. Let $E_{\rm hor}$ consist of
the $e\in E$ for which $r_e$ is dominant. The preceding argument
gives zero outside $E_{\rm hor}$, and distinct indices in this set
correspond to distinct horizontal primes in \eqref{eq:degree}.

If $E_{\rm hor}$ is empty we obtain \textup{(i)}. If it consists of
a single index $e$ of degree one, $r_e$ is birational and
$r_e^\star:\T(Z')\to\T(S_e)$ is an isometric isomorphism by
Lemma~\ref{lem:surf}\textup{(b)}. Hence \eqref{eq:min-column} is
the full coordinate \textup{(ii)}. In this case the second degree-one
prime in \eqref{eq:degree} contributes no index in $E$.

If $E_{\rm hor}=\{e,e'\}$, both degrees are one. In the two indicated
coordinates write $x=\epsilon_{ve}r_e^\star t$ and solve for $t$.
The resulting pairs are
\[
       \left(x,\ \epsilon_{ve'}\epsilon_{ve}
               r_{e'}^\star(r_e^\star)^{-1}x\right),
              \qquad x\in\T(S_e).
\]
By functoriality on transcendental classes the unsigned isometry
is induced by the birational map
$r_e^{-1}\circ r_{e'}:S_{e'}\rat S_e$. This is \textup{(iii)}.

Finally, if an index $e$ has degree two it is the only index in
$E_{\rm hor}$. The nontrivial automorphism of $k(S_e)/F$ defines
a birational involution $\iota_e$ of the original smooth surface
$S_e$. Lemma~\ref{lem:surf}\textup{(c)} gives
\[
       \epsilon_{ve}r_e^\star\T(Z')
                      =\T(S_e)^{\iota_e^\star}.
\]
The sign leaves this subspace unchanged. This is \textup{(iv)} and
exhausts the possibilities.
\end{proof}

\begin{remark}\label{rem:only}
If $I_0=\{v_0\}$, the final fibre is irreducible and \eqref{eq:adj}
gives $D_V=0$ and $K_V\simq0$. In particular the negative intersection
used to start the threefold program is unavailable. There is also no
tracked double surface left, since both distinct endpoints of any
tracked surface would have to survive. For the original component
$A_0$ we still need to know that its restrictions on the original
surfaces take $\U(A_0)$ into $\T(S_e)$, in order to apply
Lemma~\ref{lem:split} before any projection. This is exactly the
assertion supplied by Lemma~\ref{lem:one} under \eqref{eq:C}.
\end{remark}

\section{Nondegeneracy on the transcendental part}\label{sec:graph}
We will use two operations on the original restriction map. For the components which survive the fourfold program we solve linear equations in the orthogonal complement of their image. For the other components we split off full coordinates from the image itself. The order of these splittings will be the order of the contractions. Both operations take place in $B_{\rm tr}$ or its coordinate summands.

\subsection{Finiteness of the action on a surface}
All surfaces in this section are smooth, projective and integral over $k=\overline{\F}_p$. For a birational map we use the pullback convention of Section~\ref{sec:fibred}. Inverse pullback defines a left group action with the same image.

\begin{lemma}\label{lem:finite}
For such a surface $S$, the image of $\Bir(S)$ on $\T(S)$ is finite.
\end{lemma}
\begin{proof}
If $\kappa(S)=-\infty$, the surface is birationally ruled by \cite[Theorem~4.4]{Li}. By the projective bundle formula the degree-two cohomology of a projective line bundle over a smooth projective curve is generated by a fibre and the relative hyperplane class. Hence $\T(S)=0$ by Lemma~\ref{lem:surf}\textup{(b)}.

Otherwise let $S_0$ be a smooth minimal model. For nonnegative Kodaira dimension every birational map between smooth minimal surfaces is an isomorphism \cite[\S\S4.3--4.5]{Li}. Conjugation by the chosen birational identification thus gives automorphisms of $S_0$. Functoriality in Lemma~\ref{lem:surf}\textup{(b)} identifies the corresponding actions on $\T$.

Fix an automorphism $a$ of $S_0$ and a polarization $h$. The surface, $a$, its inverse, and a line bundle representing $h$ descend to a common finite subfield of $k$, which is allowed to depend on $a$. Since $a^*$ preserves $\A(S_0)$ and the intersection pairing, $\T(S_0)$ is $a^*$-stable and lies in $h^\perp$. It is therefore contained in the largest $a^*$-stable subspace of $h^\perp$. By \cite[Theorem~1.1]{ES}, $a^*$ has finite order on this last subspace, and hence on $\T(S_0)$. The polarization need not be preserved by $a$.

We still have to pass from finite order for each element to finiteness of the image. Inside $\HH(S_0)$ put
\[
 \Lambda=\T(S_0)\cap
   \left(H^2_{\et}(S_0,\Z_\ell(1))/\text{torsion}\right).
\]
This is a full lattice in $\T(S_0)$, as is seen by clearing denominators in a basis. Pullback by every automorphism and by its inverse preserves it. Choose $c=1$ for $\ell$ odd and $c=2$ for $\ell=2$. We claim that
\[
 \ker\bigl(\operatorname{GL}(\Lambda)\longrightarrow
              \operatorname{GL}(\Lambda/\ell^c\Lambda)\bigr)
\]
is torsion-free. For a nonidentity element in this kernel write $g=1+\ell^s A$ with $s\ge c$ and some entry of $A$ a unit. For a positive integer $u$ prime to $\ell$, one has $g^u\equiv1+u\ell^s A\bmod\ell^{s+1}$. Furthermore
\[
 g^\ell=1+\ell^{s+1}A+
             \sum_{j=2}^{\ell}\binom{\ell}{j}\ell^{sj} A^j
       \equiv1+\ell^{s+1}A\pmod{\ell^{s+2}} .
\]
For $2\le j<\ell$ use $\ell\mid\binom{\ell}{j}$, and for $j=\ell$ use $\ell s\ge s+2$, which explains the choice $c=2$ at the prime two. Iteration shows that $g^{u\ell^a}-1$ has an entry of valuation exactly $s+a$. Hence $g$ cannot have finite order. The whole image of $\Bir(S)$ now injects into the finite group of automorphisms of $\Lambda/\ell^c\Lambda$.
\end{proof}

\subsection{Solving the equations for the surviving components}
Write $T_e=\T(S_e)$ and use the orthogonal sum of the surface pairings. A signed birational isometry $T_e\to T_{e'}$ means a sign times pullback by a birational map $S_{e'}\rat S_e$.

\begin{lemma}\label{lem:graph}
Let $B'=\bigoplus_{e\in J}T_e$ for a finite index set $J$. A subspace $U'$ spanned by any finite family of subspaces of types \textup{(i)--(iv)} of Proposition~\ref{prop:mori} is nondegenerate.
\end{lemma}
\begin{proof}
We determine $(U')^\perp$ inside the nondegenerate space $B'$. The orthogonal complement of a sum is the intersection of the individual orthogonal complements, whether or not the sum is direct. This allows us to impose one condition at a time. Discard zero coordinates. A graph of an isomorphism involving a zero space is zero on both sides.

\smallskip
\noindent\emph{Equations on a single column.}
A zero column gives no condition. A full coordinate $T_e$ forces $y_e=0$ by nondegeneracy. For a column $(x,\epsilon f x)$ on $e,e'$ with $x\in T_e$, $\epsilon=\pm1$ and $f:T_e\to T_{e'}$ a birational isometry, the pairing with $y$ is
\[
 (x,y_e)_{S_e}+\epsilon(fx,y_{e'})_{S_{e'}}
            =(x,y_e+\epsilon f^{-1}y_{e'})_{S_e}.
\]
Requiring vanishing for every $x$ is equivalent to
\begin{equation}\label{eq:edgeTransport}
                     y_{e'}=-\epsilon f y_e .
\end{equation}
For a fixed-space column let $a=\iota^\star:T_e\to T_e$. This is an isometry and $a^2=1$, so $a$ is self-adjoint. The operator $(1+a)/2$ is a self-adjoint projector onto the fixed space, whose orthogonal complement is its kernel. This gives exactly the condition $y_e=-a y_e$.

\smallskip
\noindent\emph{Transport to a single surface.}
Use a graph with vertices $e\in J$ and one edge for each equation \eqref{eq:edgeTransport}. These vertices index double surfaces, whereas the vertices of the dual complex of $Y$ index threefolds. Multiple edges are allowed. Record vanishing and involution conditions at their respective vertices. Equations for distinct connected components involve disjoint coordinates, and the corresponding sums of coordinates are orthogonal.

Fix a connected component $C$ and choose a root $o$ and a spanning tree. For a directed edge $e\to e'$ write $b_{e'e}=-\epsilon f$ and in the reverse direction use $b_{ee'}=b_{e'e}^{-1}$, with the choice of edge understood. Starting with $t_o=1$, let $t_e:T_o\to T_e$ be the product of the transports along the unique tree path from $o$ to $e$. The tree equations are equivalent to
\[
                  y_e=t_e x\quad(e\in C),\qquad x=y_o .
\]
All $t_e$ are isometries. If a vanishing condition occurs, $x=0$ and the solution space is zero. Otherwise an edge outside the tree and an involution at a vertex respectively impose
\[
       (t_{e'}^{-1}b_{e'e}t_e)x=x,\qquad
       \bigl(t_e^{-1}(-\iota^\star)t_e\bigr)x=x .
\]
Conversely these equations together with the tree formula satisfy all the original conditions. By functoriality on $\T$ every displayed operator belongs to the image of $\Bir(S_o)$ enlarged by the central sign. Thus the group $G_C$ they generate is finite by Lemma~\ref{lem:finite}. With no extra equations it is the trivial group.

\smallskip
\noindent\emph{The pairing on solutions.}
Put $p_C=|G_C|^{-1}\sum_{g\in G_C}g$. Its image is $T_o^{G_C}$ since left multiplication permutes the summands and $p_C$ is the identity on invariant vectors. It is idempotent and self-adjoint because each adjoint is the inverse. If $x\in\im p_C$ pairs to zero with $\im p_C$, then for every $z\in T_o$ one has
\[
                 (x,z)=(p_Cx,z)=(x,p_Cz)=0.
\]
Thus $x=0$. Under the map $x\mapsto(t_e x)_{e\in C}$ the pairing on solutions is
\[
             \sum_{e\in C}(t_e x,t_e z)_{S_e}=|C|(x,z)_{S_o}.
\]
The scalar $|C|$ is nonzero in $\Ql$, including when $\ell$ divides it. The same characteristic-zero observation justifies division by $|G_C|$. An isolated vertex is included by taking the tree with no edges. Summing over $C$ proves that $(U')^\perp$ is nondegenerate. Finally $((U')^\perp)^\perp=U'$, so the radicals of $U'$ and $(U')^\perp$ both equal $U'\cap(U')^\perp$. This proves the lemma.
\end{proof}

\subsection{The original restriction map at each stage}
We return to the hypotheses of Theorem~\ref{thm:model}. Before projecting onto any coordinates, we check \eqref{eq:restrictU} for \emph{all} incidences on the original model.

For an index $v$ of a removed component, take the step at which it is removed. Lemma~\ref{lem:exception} supplies a fibration birationally associated with $A_v$. By Proposition~\ref{prop:diag}, every element of $\U(A_v)$ has the form $g^\star t$, and \eqref{eq:natural} gives the required compatibility on every original $S_e$ incident to $v$. For $v\in I_0$ with $|I_0|\ge2$, apply \eqref{eq:min-restrict}, again to every original incident surface. When $I_0=\{v_0\}$, apply Lemma~\ref{lem:one} to $A_0$ using \eqref{eq:C}. These cases exhaust the original components.

We may therefore work with the fixed vector space $H=\bigoplus_v\U(A_v)$ and the single map
\[
          \Phi=\rho|_H:H\longrightarrow B_{\rm tr},\qquad U=\im\Phi .
\]
Write $\Phi_v$ for its restriction to the summand $\U(A_v)$. At an incident edge its entry is $\epsilon_{ve} i_{ve}^*$ with the sign in Section~\ref{sec:min}, and elsewhere it is zero. We call $\Phi_v$ the column of $v$.

Let $J_i$ consist of the indices $e$ of original surfaces with $T_e\ne0$ still tracked on $\cX_i$, in the sense of Section~\ref{sec:mmp}. Write
\[
 B_i=\bigoplus_{e\in J_i}T_e,\qquad
 q_i:B_{\rm tr}\longrightarrow B_i,\qquad
 \Phi^{[i]}=q_i\Phi,\qquad U_i=\im\Phi^{[i]} .
\]
The map $q_i$ forgets the other coordinates. We use extension by zero to regard a smaller coordinate sum as a subspace of a larger one. Put
\[
 C_i=\bigoplus_{e\in J_i\setminus J_{i+1}}T_e,\qquad
 B_i=C_i\perp B_{i+1}.
\]
Let $\pi_i:B_i\to B_{i+1}$ be the second projection. We have $q_{i+1}=\pi_i q_i$, and the following diagram commutes.
\[
\begin{tikzcd}[column sep=large,row sep=large]
 H \arrow[r,"\Phi^{[i]}"] \arrow[d,equal] & U_i \arrow[r,hook] \arrow[d,two heads,"\pi_i"'] &
 C_i\perp B_{i+1} \arrow[d,"\pi_i"]\\
 H \arrow[r,"\Phi^{[i+1]}"'] & U_{i+1} \arrow[r,hook] & B_{i+1}
\end{tikzcd}
\]
The middle arrow is onto by definition, with kernel $U_i\cap C_i$. In particular $U_i$ is a \emph{projection} of the original image. No restriction map on a singular stratum of $\cX_i$ occurs in the diagram.

\subsection{Eliminating the exceptional components}
\begin{proposition}\label{prop:elim}
For every step of the fourfold program one has an orthogonal direct sum inside $B_i$,
\begin{equation}\label{eq:elimination}
 U_i=\left(\bigoplus_{e\in J_i\setminus J_{i+1}}T_e\right)
                       \perp U_{i+1}.
\end{equation}
\end{proposition}
\begin{proof}
The assertion to be proved about the kernel is the inclusion $C_i\subset U_i$. Surjectivity of the projection $U_i\to C_i$ would be insufficient. For instance the diagonal in $T\oplus T$ projects onto $T$ but meets the first summand trivially. We will construct classes whose other coordinates in $J_i$ all vanish.

\smallskip
\noindent\emph{Step 1. Identify the disappearing coordinates.}
If the step is a flip, every surface lost at this step maps to dimension at most one on the contracting side. Lemma~\ref{lem:lost} gives $T_e=0$ for each such surface. Since the $J_i$ omit zero spaces, $J_{i+1}=J_i$ in this case.

In a divisorial step let $E$ be the exceptional prime and let $v$ be its original index. Every lost surface is incident to $E$ by the tracking rule of Section~\ref{sec:mmp}. Write $V=E^\nu$ and factor its map to the centre as $V\to Z\to f_i(E)$, the second arrow finite. If $e\in J_i\setminus J_{i+1}$, the image of its current transform has dimension at least two by Lemma~\ref{lem:lost}. Thus the centre has dimension two and the corresponding prime of $D_V$ dominates $Z$. Indeed its image in $Z$ is closed and has dimension two, since the finite map to the centre preserves dimension.

Equation~\eqref{eq:excdeg} shows that there is exactly one horizontal prime of $D_V$, of degree one over $Z$. Distinct tracked surfaces have distinct generic points on $V$. Consequently at most one nonzero coordinate is lost. If none is lost then $C_i=0$ and the conclusion follows. Otherwise write $J_i\setminus J_{i+1}=\{e\}$, so $C_i=T_e$.

\smallskip
\noindent\emph{Step 2. Compute the entire projected column of $v$.}
Let $Z'\to Z$ be a smooth projective resolution and $g:A_v\rat Z'$ the induced rational map. The valuation of $k(A_v)$ defined by $S_e$ has the same local ring as the prime over its tracked transform on $V$, since all preceding steps were isomorphisms there. The map $r_e=g|_{S_e}$ is dominant and induces an isomorphism
\[
                     k(Z')=k(Z)\xrightarrow{\sim} k(S_e).
\]
For this assertion one may compare the two maps from the valuation ring to $Z$, one through $V$ and one through $Z'$ as in the proof of Proposition~\ref{prop:mori}. They agree by separatedness, and the residue extension at the horizontal prime has degree one. Thus $r_e^\star:\T(Z')\to T_e$ is an isometric isomorphism by Lemma~\ref{lem:surf}\textup{(b)}.

For any other $e'\in J_i$ not incident to $v$, the $e'$-entry of $\Phi_v$ is zero by definition. For an incident $e'\ne e$, its prime on $V$ is vertical by uniqueness of the horizontal prime. Its image on $Z$ is proper. The restriction $r_{e'}=g|_{S_{e'}}$ consequently cannot meet the generic point of $Z'$ in its image. Lemma~\ref{lem:surf}\textup{(a)} gives $r_{e'}^\star\T(Z')=0$.

For a prescribed $a\in T_e$ choose
\[
          t=(r_e^\star)^{-1}(\epsilon_{ve} a),\qquad
          x=g^\star t\in\U(A_v).
\]
Using \eqref{eq:natural} at each incidence and $\epsilon_{ve}^2=1$ gives
\begin{equation}\label{eq:pivotcolumn}
   (q_i\Phi_v(x))_{e'}=
   \begin{cases}
       a,& e'=e,\\
       0,& e'\in J_i\setminus\{e\}.
   \end{cases}
\end{equation}
This proves $C_i\subset U_i$. The construction places no condition on the entries of $\Phi_v(x)$ outside $J_i$. They have already been projected away. This is where we use the order of the contractions.

\smallskip
\noindent\emph{Step 3. Split the kernel by extension by zero.}
We have $\pi_i(U_i)=U_{i+1}$. Given $b\in U_{i+1}$, choose $(a,b)\in U_i$ in the decomposition $B_i=C_i\perp B_{i+1}$. The inclusion just proved supplies $(a,0)\in U_i$. Subtraction gives $(0,b)\in U_i$, independently of the choice of lift. Conversely every $(a,b)\in U_i$ has $b\in U_{i+1}$. Hence the two indicated coordinate subspaces sum to $U_i$, their intersection is zero and their pairing is zero. This proves \eqref{eq:elimination} without assuming nondegeneracy of $U_i$ or $U_{i+1}$.
\end{proof}

\subsection{Reassembling the primitive pairing}
\begin{proof}[Proof of Theorem~\ref{thm:model}]
The index sets are nested, and $J_0$ includes every original nonzero surface space. Repeated application of Proposition~\ref{prop:elim} gives the identity on the original model
\begin{equation}\label{eq:allSteps}
     U=U_0=\left(\bigoplus_{e\in J_0\setminus J_m}T_e\right)\perp U_m .
\end{equation}
The first sum is orthogonal because its terms are distinct coordinates and each index disappears at just one step. Each term is nondegenerate by \eqref{eq:orthA}.

If $I_0$ has one element, $J_m$ is empty because a tracked double surface must have two distinct surviving endpoints. Thus $U_m=0$ and \eqref{eq:allSteps} gives $U=B_{\rm tr}$. The hypothesis on $A_0$ entered earlier in verifying \eqref{eq:restrictU} for the original image.

If $|I_0|\ge2$, every removed column vanishes after applying $q_m$, again because both endpoints of a tracked surface survive. Thus
\[
                U_m=\sum_{v\in I_0}\im(q_m\Phi_v).
\]
For each $v$ apply Proposition~\ref{prop:mori} to the subset of its tracked incidences lying in $J_m$. Extending by zero on the nonincident coordinates gives precisely one of the four types of subspaces in Lemma~\ref{lem:graph}. That lemma applies to their sum, even when columns overlap. It follows that $U_m$ is nondegenerate.

In both cases \eqref{eq:allSteps} gives nondegeneracy of $U$. Lemma~\ref{lem:split} then gives nondegeneracy on $P\cap\im\rho$. Proposition~\ref{prop:saito} proves weight--monodromy over the extension in \textup{(SS)}, and descent as in Section~\ref{sec:intro} proves it over $K$.
\end{proof}

\subsection{The two external inputs and the main theorem}
It remains to obtain the model and, if necessary, the inclusion \eqref{eq:C}. We use two recent results with different roles. From \cite[Theorem A]{SR} we use a modification with the entire generic fibre unchanged. From \cite{Tate} we use the announced surjectivity for divisor classes on smooth projective varieties over finite fields. The latter input is needed only for a single minimum component when \eqref{eq:C} has not already been verified by another argument.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Choose a closed immersion $X\hookrightarrow\PP^n_K$ and take the schematic closure $\cX^{\rm cl}$ in $\PP^n_{\OO_K}$. This model is projective, hence separated and of finite type over $\OO_K$. To see flatness, work in a standard affine chart with polynomial ring $B$ over $\OO_K$ and generic ideal $J\subset B[1/\pi]$. The ideal of the closure is $J\cap B$. The map
\[
          B/(J\cap B)\ \hookrightarrow\ B[1/\pi]/J
\]
is injective, so its source has no $\pi$-torsion. Torsion-free modules over the discrete valuation ring are flat. The generic fibre of the closure is the given smooth $X$.

Apply the semistable reduction theorem \cite[Theorem A]{SR} to $\cX^{\rm cl}$. Its generic fibre is smooth and the residue field of $K$ is perfect. After a finite extension $K'/K$, the theorem supplies a blowup with centre supported on the special fibre, with Zariski-local \'etale charts over the standard semistable model
\[
   \Spec\OO_{K'}[x_1,\ldots,x_4]/(x_1\cdots x_r-\pi'),
                  \qquad 1\le r\le4 ,
\]
where $\pi'$ is a uniformizer. Since $K$ is complete, the valuation extends uniquely to $K'$ and the valuation ring in the statement of \cite[Theorem A]{SR} is $\OO_{K'}$. The coherent ideal defining the centre is the unit ideal on the generic fibre, where its blowup is the identity. The blowup is projective over the base-changed closure, so it is projective over $\OO_{K'}$.

For regularity at a point of the special fibre, absorb the unit factors of the product into one of its vanishing parameters. With two or more vanishing factors the local equation has linear term $-\pi'$ in the regular ambient local ring. With one vanishing factor the equation solves for that factor. In both cases the quotient is regular. The uniformizer is a nonzerodivisor there, and its divisor is the sum of the distinct coordinate divisors with coefficient one. Their intersections are smooth over the residue field by the same chart. These properties pass through the \'etale chart maps. That the charts are available on Zariski neighbourhoods ensures that the local branches of the fibre are distinguishable on the model itself. The generic fibre is $X_{K'}$, on which the chosen trivialization of a power of $\omega_X$ remains a trivialization. Thus \textup{(SS)} holds. We may further split the strata by an unramified extension.

Form $I_0$ as in \eqref{eq:height}. If $|I_0|\ge2$, Theorem~\ref{thm:model}\textup{(i)} applies. Suppose $I_0=\{v_0\}$. Fix a finite field of definition $k_0$ of the smooth projective component $A_0$ and write $A_{0,k_0}$ for a model over it. The finite-field statement of \cite{Tate} gives the surjectivity of
\[
 \operatorname{Pic}(A_{0,k_0})\otimes_{\Z}\Ql
  \longrightarrow H^2_{\et}(A_0,\Ql(1))^{\operatorname{Gal}(k/k_0)}
\]
over $k_0$ and over every finite extension. Only this rational statement is used. In fact the surface case suffices by the de Jong--Morrow reduction \cite[Corollary 0.3 and Theorem 4.3]{Mo}.

For an incident $i_e:S_e\hookrightarrow A_0$ and an integral divisor class $d$ on $S_e$, choose $k_0$ large enough to define the data. Hard Lefschetz gives a unique solution $z$ of
\[
                   h_{A_0}\cup z=(i_e)_*d .
\]
Uniqueness makes $z$ invariant under $\operatorname{Gal}(k/k_0)$, so the preceding surjectivity gives $z\in\A(A_0)$. This proves \eqref{eq:C} as in Lemma~\ref{lem:one}. Theorem~\ref{thm:model}\textup{(ii)} applies. Finally, the finite-extension argument in Section~\ref{sec:intro} gives \eqref{eq:wm} over $K$ for every $\ell\ne p$.
\end{proof}

\begin{remark}
The semistable theorem used here is the modification statement in \cite{SR}. Resolution of singularities alone would allow multiplicities in the special fibre. Appendix~A of \cite{SR} describes the dependence of that exposition on the separate formal development. Both \cite{SR} and \cite{Tate} are used as stated in their December 2026 versions. Neither enters the proof of Theorem~\ref{thm:model}.
\end{remark}

\section{Examples and consequences on a fixed model}\label{sec:inputs}
\subsection{Cycle classes and examples}
A projective strictly semistable model with $K_{\cX/\OO_K}\simq0$ has every component of minimum order. Indeed a rational function giving a vertical principal divisor is constant on the generic fibre, so its orders are equal on a reduced fibre. When there are at least two components, Theorem~\ref{thm:model}\textup{(i)} applies. With just one smooth component the result follows by good reduction. Thus no Tate hypothesis is needed for this class of models.

Here is a useful test when there is a unique minimum. Suppose on $A_0$ every rational one-cycle supported on the incident double surfaces which is numerically equivalent to a complete intersection of $h_{A_0}$ with a rational divisor has the same $\ell$-adic class as that complete intersection. This implies \eqref{eq:C}. In fact for $C=(i_e)_*D$, solve
\[
       h_{A_0}\cdot D'\cdot L=C\cdot L
             \qquad\text{for every } L\in\NS(A_0)_\Q .
\]
The index theorem for divisors gives a unique solution $D'\in\NS(A_0)_\Q$. The stated test upgrades the equality of intersection numbers to equality of cohomology classes. In particular the standard conjecture of numerical versus homological equivalence for one-cycles on $A_0$ would suffice. If $\A(A_0)=\HH(A_0)$, hard Lefschetz directly gives \eqref{eq:C}.

\begin{example}[A nontrivial restriction image]\label{ex:cycle}
Let $\mathcal S$ be a smooth projective K3 model over $\OO_K$ with geometric special fibre $S$, and let $\mathcal E$ be a split semistable elliptic curve model whose special fibre is a polygon of $n\ge3$ projective lines. The product is strictly semistable, and its generic fibre has trivial canonical bundle in the sense used here. On each component $S\times\PP^1$ the two restrictions from $\T(S)$ are the identity. With cyclic orientations the map on the transcendental part is
\[
         \T(S)^n\longrightarrow\T(S)^n,\qquad
         (x_i)_i\longmapsto (x_{i+1}-x_i)_i .
\]
The image consists precisely of tuples $(z_i)$ with $\sum_i z_i=0$. The inclusion follows by telescoping. For the converse set $x_1=0$ and solve $x_{i+1}=x_i+z_i$ successively. The sum condition gives $x_{n+1}=x_1$. A tuple $(y_i)$ is orthogonal to the image precisely when
\[
     0=\sum_i(x_{i+1}-x_i,y_i)_S
        =\sum_i(x_i,y_{i-1}-y_i)_S
        \qquad\text{for every }(x_i).
\]
Nondegeneracy on each factor forces $y_{i-1}=y_i$. The orthogonal complement is the diagonal, with form $n(\ ,\ )_S$. For $\T(S)\ne0$ the components fail the hypothesis $\rho_{\rm Pic}=b_2$ of \cite{Ito}, while the restriction test above applies. The product also has an independent proof by K\"unneth.
\end{example}

\begin{example}[A reducible fibre with just one minimum]
Blow up a smooth projective model with trivial relative canonical class along a smooth geometrically connected surface $S$ inside its special fibre. Locally the centre has ideal $(\pi,z)$, where $z$ is a parameter on the fibre. In the chart in which $z$ generates the transformed ideal, write $\pi=zu$. The special fibre has equation $zu=0$. The locus $z=0$ is exceptional, $u=0$ is the strict transform of the old fibre, and they meet transversally along $z=u=0$. The other chart has $z=\pi v$ and its special fibre lies entirely on the exceptional component. This proves that both components have multiplicity one. The old fibre is unchanged as a variety because its centre is Cartier in it.

Write $b$ for the blowup and $E$ for the exceptional divisor. Since the centre is regular of codimension two, the blowup formula is
\[
     K_{\operatorname{Bl}_S\cX/\OO_K}=b^*K_{\cX/\OO_K}+E .
\]
Thus the exceptional coefficient in \eqref{eq:height} is one and the strict transform has coefficient zero. The morphism $a:E\to S$ is the projective bundle of the rank-two normal bundle, and the double surface is a section $j:S\hookrightarrow E$. For $t\in\T(S)$ the class $a^*t$ belongs to $\U(E)$ by Proposition~\ref{prop:diag}, applied to this projective line bundle. On the section one gets $j^*a^*t=t$. This realizes a full coordinate in Proposition~\ref{prop:elim}.
\end{example}

\begin{example}[Two contractions in succession]\label{ex:two}
We give a geometric example in which the column at the second contraction has a nonzero entry on the surface lost at the first. Let $\mathcal S/\OO_K$ be a smooth projective K3 model and let $\mathcal E/\OO_K$ be an elliptic scheme, with geometric special fibres $S$ and $E$. Set $T=\T(S)$. Start with $\mathcal S\times_{\OO_K}\mathcal E$, whose special fibre is $A=S\times E$. Blow up $\mathcal E$ at the closed point of the zero section on the special fibre. The new special fibre consists of $E$ and an exceptional projective line meeting at one point. Blow up a rational point of that line away from the intersection. Take the product of the resulting surface over $\OO_K$ with $\mathcal S$. Since $\mathcal S$ is flat over $\OO_K$, these operations on the product are blowups along two successive copies of the special K3 surface. Each centre lies on just one component, at points where the morphism to the base is smooth. The local calculation with the ideal $(\pi,z)$ in the preceding example applies at each step.

The special fibre now has three components, in a chain
\[
\begin{tikzcd}[column sep=huge]
 A=S\times E \arrow[r,"{e_2}"] &
 B=S\times\PP^1 \arrow[r,"{e_1}"] &
 C=S\times\PP^1 .
\end{tikzcd}
\]
The arrows give the chosen orientations, and each intersection is $S$. The subscripts indicate the order of disappearance. For each of $B$ and $C$ the projection to $S$ is a projective line bundle, so Proposition~\ref{prop:diag} identifies its $\U$-space with the pullback of $T$. The starting relative canonical bundle is trivial. For $\mathcal S$ a trivializing form on the generic fibre has vertical divisor a multiple of its single reduced special fibre, which is principal. The analogous assertion holds for $\mathcal E$. The first blowup adds the exceptional prime with coefficient one. The pullback of that prime under the second blowup is $B+C$, and the second discrepancy contributes one further $C$. Thus the normalized vertical divisor is $B+2C$. Contracting $C$ and then the resulting transform of $B$ reverses the two blowups. Each inverse blowup is a projective contraction with relative Picard number one, since the target is regular and the only exceptional prime is the exceptional divisor. On a line of an exceptional fibre the exceptional divisor has degree $-1$, while the pullback from the target and the total special fibre have degree zero. Both contractions are therefore negative steps for $K+Y$.

In the order $(e_1,e_2)$, and setting the class on $A$ equal to zero, the columns from $C$ and $B$ give
\[
 \begin{array}{rcl}
        T\oplus T&\longrightarrow&T\oplus T\\
        (t,s)&\longmapsto&(t-s,s).
 \end{array}
\]
Indeed the restrictions from $B$ to its two sections are both the identity on $T$ before inserting incidence signs. The column of $C$ gives $(t,0)$, while that of $B$ gives $(-s,s)$. Once $e_1$ has been projected away, the latter column gives arbitrary $s$ in the only remaining coordinate. On the original model, adding $(s,0)$ to $(-s,s)$ realizes $(0,s)$. This is exactly the subtraction in Proposition~\ref{prop:elim}. When $T\ne0$, the column of $B$ alone could never have supplied this pure second coordinate before the first step.

We can also check \eqref{eq:C} directly in this example. The strict transform of $A$ is isomorphic to $A$ because the first centre is Cartier in $A$ and the second is disjoint from it. Let $p_S,p_E$ be its projections and $\eta$ the class of a point of $E$. By K\"unneth and $H^1(S)=0$, the restricted polarization has the form $h_A=p_S^*H+\lambda p_E^*\eta$, with $H$ ample and $\lambda>0$, as is seen by restricting to the two factors. For a divisor class $d$ on $S$ put
\[
 b=\frac{H\cdot d}{H^2},\qquad D=\frac{d-bH}{\lambda}.
\]
Then $H\cdot D=0$ and $\lambda D+bH=d$. Writing $i:S\hookrightarrow A$ for the incident fibre, we get
\[
 h_A\cup(p_S^*D+b p_E^*\eta)
   =p_S^*(H\cup D)+p_S^*(\lambda D+bH)\cup p_E^*\eta
   =i_*d.
\]
Here $H\cup D=0$ by the trace isomorphism in top degree on $S$. This verifies the unique-minimum hypothesis on the original component without invoking divisorial Tate.
\end{example}

\subsection{The rank of the third power of monodromy}

The calculation of Chiarellotto and Lazda \cite[Proposition 11.11]{CL} illustrates the role of the extreme weights. Let $\Delta(Y)$ be the dual complex of the geometric special fibre. There is one $a$-simplex for each connected component of an $(a+1)$-fold intersection, with face maps induced by inclusions of strata.

\begin{corollary}\label{cor:rank}
Let $X/K$ be as in Theorem~\ref{thm:main}. Suppose that $\cX$ is a projective strictly semistable model with $K_{\cX/\OO_K}\simq0$. Then for every $\ell\ne p$,
\[
   \operatorname{rank}\bigl(N^3:V^3\longrightarrow V^3(-3)\bigr)
                 =\dim_{\Ql} H^3(\Delta(Y),\Ql).
\]
In particular, if $\Delta(Y)$ triangulates the three-sphere, the Jordan form of $N$ has exactly one block of size four.
\end{corollary}
\begin{proof}
The observation at the start of this section gives weight--monodromy by Theorem~\ref{thm:model}\textup{(i)} or by good reduction. The row $E_1^{a,0}$ is the complex of the spaces $H^0(Y^{(a+1)},\Ql)$ with alternating restrictions. This is the cellular cochain complex of $\Delta(Y)$. Hence
\[
       E_2^{3,0}=H^3(\Delta(Y),\Ql).
\]
The weights on $V^3$ lie between zero and six. By weight--monodromy the filtration $M$ has $M_{-4}=0$, $M_3=V^3$, and $\Gr^M_{-3}V^3$ has dimension $\dim E_2^{3,0}$, since both account for all eigenvalues of weight zero. Now $N^3$ kills $M_2$ and induces an isomorphism from $\Gr^M_3V^3$ onto $\Gr^M_{-3}V^3(-3)$. This gives the formula. Since $N^4=0$, each block of size four contributes one to this rank and all smaller blocks contribute zero.
\end{proof}

\begin{remark}[The extreme weights]\label{rem:extreme}
There is also a direct check of the rank calculation which separates it from the middle pairing in Section~\ref{sec:pair}. This is the degree-zero positivity argument of \cite[\S2.13]{RZ} and \cite[\S4]{Ito}. For a proper strictly semistable threefold put
\[
  C^a_\Delta=H^0(Y^{(a+1)},\Ql),\qquad
  \delta:C^2_\Delta\longrightarrow C^3_\Delta
\]
with $\delta$ the alternating restriction. Give these spaces the standard dot products in their bases of connected components. In the bottom row $E_2^{3,0}=\operatorname{coker}\delta$. At the opposite end, $E_1^{-3,6}(3)$ is $C^3_\Delta$ and the outgoing differential has target $H^2(Y^{(3)},\Ql(1))$. Taking the trace on each connected triple curve identifies this target with the dual of $C^2_\Delta$. The Gysin map of each geometric point has trace one on its incident curve, with the incidence sign. Thus the outgoing map is $\delta^{\mathsf t}$ up to a common sign. There is no incoming differential at this end. Consequently $N^3$ on the second page is the natural map
\[
          \ker\delta^{\mathsf t}\longrightarrow
            C^3_\Delta/\im\delta,\qquad x\longmapsto [x].
\]
The incidence matrix is integral. Over $\Q$ the standard dot product is positive definite, so $C^3_\Delta$ is the direct sum of the image and its orthogonal complement after extending this rational decomposition to $\Ql$. This proves bijectivity. Since $N^3$ lowers the weight filtration by six and the only weights lie in $[0,6]$, it factors through the indicated top and bottom graded pieces. The factorization proves the same rank identity on the abutment without any information about $N$ between weights four and two. The latter map is the one addressed by the restriction calculation of this paper.
\end{remark}

\subsection{Maximal monodromy and Type IV}
Let $\cX/\OO_K$ be projective and strictly semistable, with $K/\Q_p$ finite and $p>5$. Assume the Calabi--Yau conditions of \cite[Definition 11.1]{CL}. Thus the generic fibre is geometrically simply connected, has trivial canonical bundle and satisfies $H^i(X,\OO_X)=0$ for $i=1,2$. Assume also that the relative logarithmic canonical bundle is trivial. This implies the canonical class hypothesis of Corollary~\ref{cor:rank}. Indeed, for the divisorial log structures the relative log canonical divisor is
\[
       K_{\cX/\OO_K}+Y-f^*([s])=K_{\cX/\OO_K},
\]
where $f:\cX\to\Spec\OO_K$ is the structure map, $[s]$ denotes the closed point on the base and the fibre is reduced.

In this setting one therefore has
\[
       N^3\ne0
       \quad\Longleftrightarrow\quad
       Y\ \text{is a combinatorial Calabi--Yau of Type IV}.
\]
The forward implication is \cite[Theorem 11.5]{CL}. In the other direction, Definition~11.3 of that paper requires the dual complex of a Type IV fibre to triangulate $S^3$. Thus its top cohomology over $\Ql$ is one-dimensional. By Corollary~\ref{cor:rank},
\[
       \operatorname{rank}N^3=\dim H^3(S^3,\Ql)=1 .
\]
In particular this gives the converse in \cite[Proposition~11.11]{CL} in our setting. The direct argument in Remark~\ref{rem:extreme} shows precisely why this last conclusion needs only the extreme weights. One cannot recover the isomorphism between weights four and two from the rank of $N^3$ alone. To see this at the level of filtered linear algebra, a length-four Jordan chain with weights $6,4,2,0$ still contributes rank one to $N^3$ after adjoining a one-dimensional weight-four summand and a one-dimensional weight-two summand on which $N$ vanishes. The map from weight four to weight two then has a kernel and a cokernel. This distinction accounts for the separate role of the middle calculation in Section~\ref{sec:graph}.

\clearpage
\phantomsection
\addcontentsline{toc}{section}{References}
\begingroup\linespread{0.988}
\endgroup

\small
\begin{thebibliography}{BKV22}
\setlength{\itemsep}{4.2pt plus 1pt}
\bibitem[BKV22]{BKV} F. Binda, H. Kato and A. Vezzani, \emph{On the $p$-adic weight-monodromy conjecture for complete intersections in toric varieties}. \arxiv{2207.00369}.
\bibitem[BL19]{BL} L. A. Betts and D. Litt, \emph{Semisimplicity and weight-monodromy for fundamental groups}. \arxiv{1912.02167}.
\bibitem[Boy09]{Boy} P. Boyer, \emph{Monodromie du faisceau pervers des cycles \'evanescents de quelques vari\'et\'es de Shimura simples}, Invent. Math. \textbf{177} (2009), 239--280.
\bibitem[Boy10]{BoyP} P. Boyer, \emph{Conjecture de monodromie-poids pour quelques vari\'et\'es de Shimura unitaires}, Compos. Math. \textbf{146} (2010), 367--403.
\bibitem[BS83]{BS} S. Bloch and V. Srinivas, \emph{Remarks on correspondences and algebraic cycles}, Amer. J. Math. \textbf{105} (1983), 1235--1253.
\bibitem[BW17]{BW} C. Birkar and J. Waldron,
\emph{Existence of Mori fibre spaces for $3$-folds in char $p$},
Adv. Math. \textbf{313} (2017), 62--101. \arxiv{1410.4511}.
\bibitem[Car12]{Car} A. Caraiani, \emph{Local-global compatibility and the action of monodromy on nearby cycles}, Duke Math. J. \textbf{161} (2012), 2311--2413. \arxiv{1010.2188}.
\bibitem[CL16]{CL} B. Chiarellotto and C. Lazda, \emph{Combinatorial degenerations of surfaces and Calabi--Yau threefolds}, Algebra Number Theory \textbf{10} (2016), 2235--2266. Numbering as in \arxiv{1602.04063}.
\bibitem[CP08]{CP} V. Cossart and O. Piltant,
\emph{Resolution of singularities of threefolds in positive characteristic}, I and II,
J. Algebra \textbf{320} (2008), 1051--1082, and \textbf{321} (2009), 1836--1976.
\bibitem[Cre98]{Crew} R. Crew, \emph{Finiteness theorems for the cohomology of an overconvergent isocrystal on a curve}, Ann. Sci. \'Ecole Norm. Sup. (4) \textbf{31} (1998), 717--763.
\bibitem[Dat06]{Dat} J.-F. Dat, \emph{Espaces sym\'etriques de Drinfeld et correspondance de Langlands locale}, Ann. Sci. \'Ecole Norm. Sup. (4) \textbf{39} (2006), 1--74.
\bibitem[Dat07]{DatT} J.-F. Dat, \emph{Th\'eorie de Lubin--Tate non-ab\'elienne et repr\'esentations elliptiques}, Invent. Math. \textbf{169} (2007), 75--152.
\bibitem[Del71]{DelH} P. Deligne, \emph{Th\'eorie de Hodge I}, Actes du Congr\`es international des math\'ematiciens (Nice, 1970), vol. 1, Gauthier-Villars, 1971, 425--430.
\bibitem[Del74]{DelI} P. Deligne, \emph{La conjecture de Weil I}, Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{43} (1974), 273--307.
\bibitem[Del80]{DelII} P. Deligne, \emph{La conjecture de Weil II}, Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{52} (1980), 137--252.
\bibitem[dJ96]{dJ} A. J. de Jong, \emph{Smoothness, semi-stability and alterations}, Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{83} (1996), 51--93.
\bibitem[dS05]{Shalit} E. de Shalit, \emph{The $p$-adic monodromy-weight conjecture for $p$-adically uniformized varieties}, Compos. Math. \textbf{141} (2005), 101--120.
\bibitem[EK23]{EK} H. Esnault and M. Kerz, \emph{Semistable Lefschetz pencils}. \arxiv{2311.15886v3}.
\bibitem[ES13]{ES} H. Esnault and V. Srinivas,
\emph{Algebraic versus topological entropy for surfaces over finite fields},
Osaka J. Math. \textbf{50} (2013), 827--846. \arxiv{1105.2426}.
\bibitem[Ful98]{Fu} W. Fulton, \emph{Intersection Theory}, 2nd ed.,
Ergebnisse der Mathematik und ihrer Grenzgebiete (3), vol. 2, Springer, 1998.
\bibitem[GNT19]{GNT} Y. Gongyo, Y. Nakamura and H. Tanaka,
\emph{Rational points on log Fano threefolds over a finite field},
J. Eur. Math. Soc. \textbf{21} (2019), 3759--3795. Numbering as in \arxiv{1512.05003v3}.
\bibitem[Goe26]{Goel} D. Goel, \emph{Deligne's Weight-Monodromy Conjecture Proved for Complete Intersections in Classical Flag Varieties}, preprint, 2026. \href{https://hexagonmath.org/2612.03664v1}{Hexagon 2612.03664v1}.
\bibitem[HT01]{HT} M. Harris and R. Taylor, \emph{The Geometry and Cohomology of Some Simple Shimura Varieties}, Annals of Mathematics Studies 151, Princeton Univ. Press, 2001.
\bibitem[HW23]{HW} C. Hacon and J. Witaszek,
\emph{On the relative minimal model program for fourfolds in positive and mixed characteristic},
Forum Math. Pi \textbf{11} (2023), e10.
\href{https://doi.org/10.1017/fmp.2023.6}{doi:10.1017/fmp.2023.6}. Numbering as published.
\bibitem[HZ23]{HZ} D. Hansen and B. Zavyalov, \emph{Arithmetic properties of $\ell$-adic \'etale cohomology and nearby cycles of rigid analytic spaces}. \arxiv{2301.01800}.
\bibitem[Ito04]{Ito} T. Ito, \emph{Weight-monodromy conjecture for certain threefolds in mixed characteristic},
Int. Math. Res. Not. \textbf{2004}, no. 2, 69--87. \arxiv{math/0212109}.
\bibitem[Ito05a]{ItE} T. Ito, \emph{Weight-monodromy conjecture over equal characteristic local fields}, Amer. J. Math. \textbf{127} (2005), 647--658. \arxiv{math/0308141}.
\bibitem[Ito05b]{ItU} T. Ito, \emph{Weight-monodromy conjecture for $p$-adically uniformized varieties}, Invent. Math. \textbf{159} (2005), 607--656. \arxiv{math/0301201}.
\bibitem[Ito21]{KI} K. Ito, \emph{On a torsion analogue of the weight-monodromy conjecture}, Doc. Math. \textbf{26} (2021), 1729--1770. \arxiv{2008.11905}.
\bibitem[IZ26]{IZ} K. Ito and H. Zou, \emph{Semisimplicity, purity and Mumford--Tate conjecture for hyper-K\"ahler varieties}, preprint, 2026. \arxiv{2610.07890}.
\bibitem[Jan89]{Jan} U. Jannsen, \emph{On the $\ell$-adic cohomology of varieties over number fields and its Galois cohomology}, in \emph{Galois Groups over $\Q$}, Math. Sci. Res. Inst. Publ. 16, Springer, 1989, 315--360.
\bibitem[KX16]{KX} J. Koll\'ar and C. Xu, \emph{The dual complex of Calabi--Yau pairs}, Invent. Math. \textbf{205} (2016), 527--557. \arxiv{1503.08320}.
\bibitem[Lie13]{Li} C. Liedtke, \emph{Algebraic surfaces in positive characteristic},
in \emph{Birational Geometry, Rational Curves, and Arithmetic}, Springer, 2013, 229--292. \arxiv{0912.4291v4}.
\bibitem[LP16]{LP} C. Lazda and A. P\'al, \emph{Rigid Cohomology over Laurent Series Fields}, Algebra and Applications 21, Springer, 2016.
\bibitem[Mat15]{Mat} Y. Matsumoto, \emph{Good reduction criterion for K3 surfaces}, Math. Z. \textbf{279} (2015), 241--266. \arxiv{1401.1261}.
\bibitem[Mie19]{Mie} Y. Mieda, \emph{Note on weight-monodromy conjecture for $p$-adically uniformized varieties}, Proc. Amer. Math. Soc. \textbf{147} (2019), 1911--1920. \arxiv{1411.5959}.
\bibitem[Mil13]{MilEt} J. S. Milne, \emph{Lectures on \'etale cohomology},
version 2.21, 2013, \S16.
\href{https://jmilne.org/math/CourseNotes/LEC.pdf}{Course notes}.
\bibitem[Mok93]{Mok} A. Mokrane, \emph{La suite spectrale des poids en cohomologie de Hyodo--Kato}, Duke Math. J. \textbf{72} (1993), 301--337.
\bibitem[Mor19]{Mo} M. Morrow, \emph{A variational Tate conjecture in crystalline cohomology},
J. Eur. Math. Soc. \textbf{21} (2019), 3467--3511. \arxiv{1408.6783}.
\bibitem[Nak00]{Nak} C. Nakayama, \emph{Degeneration of $\ell$-adic weight spectral sequences}, Amer. J. Math. \textbf{122} (2000), 721--733.
\bibitem[Nak05]{Nakk05} Y. Nakkajima, \emph{$p$-adic weight spectral sequences of log varieties}, J. Math. Sci. Univ. Tokyo \textbf{12} (2005), 513--661.
\bibitem[Nak26]{Nakk} Y. Nakkajima, \emph{A wide class of new examples where the monodromy-weight conjecture holds}, preprint, 2026. \arxiv{2612.24613}.
\bibitem[NX16]{NX} J. Nicaise and C. Xu, \emph{The essential skeleton of a degeneration of algebraic varieties}, Amer. J. Math. \textbf{138} (2016), 1645--1667. \arxiv{1307.4041}.
\bibitem[OAI26]{Tate} OpenAI, \emph{The Tate conjecture for divisors in positive characteristic},
\href{https://github.com/openai/math/tree/main/preprints/The-Tate-conjecture-for-divisors-in-positive-characteristic-December-19-2026}{preprint of 19 December 2026}.
\bibitem[PT15]{PT} S. Patrikis and R. Taylor, \emph{Automorphy and irreducibility of some $\ell$-adic representations}, Compos. Math. \textbf{151} (2015), 207--229. \arxiv{1307.1640}.
\bibitem[RX07]{RX} W. Raskind and X. Xarles, \emph{On the \'etale cohomology of algebraic varieties with totally degenerate reduction over $p$-adic fields}, J. Math. Sci. Univ. Tokyo \textbf{14} (2007), 261--291. \arxiv{math/0306123}.
\bibitem[RZ82]{RZ} M. Rapoport and T. Zink,
\emph{\"Uber die lokale Zetafunktion von Shimuravariet\"aten. Monodromiefiltration und verschwindende Zyklen in ungleicher Charakteristik},
Invent. Math. \textbf{68} (1982), 21--101.
\bibitem[Sai00]{Sa} M. Saito, \emph{Monodromy filtration and positivity},
Kyoto University preprint RIMS-1282, \arxiv{math/0006162v11}, especially \S2.7.
\bibitem[Sai03]{TS} T. Saito, \emph{Weight spectral sequences and independence of $\ell$}, J. Inst. Math. Jussieu \textbf{2} (2003), 583--634.
\bibitem[Sch12]{Sch} P. Scholze, \emph{Perfectoid spaces}, Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{116} (2012), 245--313. \arxiv{1111.4914}.
\bibitem[Sch13]{Survey} P. Scholze, \emph{Perfectoid spaces. A survey}, Current Developments in Mathematics 2012, Int. Press, 2013, 193--227. \arxiv{1303.5948}.
\bibitem[Sch73]{Schmid} W. Schmid, \emph{Variation of Hodge structure. The singularities of the period mapping}, Invent. Math. \textbf{22} (1973), 211--319.
\bibitem[SGA7]{SGA} A. Grothendieck, M. Raynaud and D. S. Rim, \emph{Groupes de monodromie en g\'eom\'etrie alg\'ebrique I}, SGA 7 I, Lecture Notes in Math. 288, Springer, 1972. See Exp.~IX.
\bibitem[Shi11]{Shin} S. W. Shin, \emph{Galois representations arising from some compact Shimura varieties}, Ann. of Math. (2) \textbf{173} (2011), 1645--1741.
\bibitem[SR26]{SR} Anonymous, \emph{Semistable reduction over discrete valuation rings and curves},
\href{https://www.math.ias.edu/~bhatt/resolutions/res-semistable-reduction-2026-12-08.pdf}{exposition dated 8 December 2026}, Theorem A and Appendix A.
See the \href{https://www.math.ias.edu/~bhatt/resolutions/}{hosting note by B. Bhatt and J. Koll\'ar}.
\bibitem[ST68]{ST} J.-P. Serre and J. Tate, \emph{Good reduction of abelian varieties}, Ann. of Math. (2) \textbf{88} (1968), 492--517.
\bibitem[Stacks]{Stacks} The Stacks Project Authors, \emph{The Stacks Project},
\href{https://stacks.math.columbia.edu/tag/0C6L}{Tag 0C6L}, Curves of genus zero, Lemma 53.10.3.
\bibitem[Ste76]{Steen} J. H. M. Steenbrink, \emph{Limits of Hodge structures}, Invent. Math. \textbf{31} (1976), 229--257.
\bibitem[Ter98]{Ter} T. Terasoma, \emph{Monodromy weight filtration is independent of $\ell$}, preprint (1998). \arxiv{math/9802051}.
\bibitem[TY07]{TY} R. Taylor and T. Yoshida, \emph{Compatibility of local and global Langlands correspondences}, J. Amer. Math. Soc. \textbf{20} (2007), 467--493.
\bibitem[Wal18]{Waldron} J. Waldron,
\emph{The LMMP for log canonical $3$-folds in characteristic $p>5$},
Nagoya Math. J. \textbf{230} (2018), 48--71.
\href{https://doi.org/10.1017/nmj.2017.2}{doi:10.1017/nmj.2017.2}.
\bibitem[Wea23]{Wear} P. Wear, \emph{Perfectoid covers of abelian varieties and the weight-monodromy conjecture}. \arxiv{2303.05610}.
\bibitem[Zha26]{Zha} C. Zhang, \emph{A Topological Obstruction to Algebraic Approximation under Tilting}, preprint, 2026. \href{https://hexagonmath.org/2612.05383v1}{Hexagon 2612.05383v1}.
\end{thebibliography}
\end{document}